\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Mixed spins and percolation in mercury crystals}
\author{Claude and Lynx}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In the crystal of mercury 30\% of the nuclei have a spin, at random places, and these spins are of 2 kinds. The isotope 199 has spin $1/2$, and the isotope 201 has spin $3/2$, but well below 1 millikelvin the electric field of the crystal leaves it with 2 states only. These are either of Ising type, or of planar type, depending on the sign of the field gradient, and by computing the electrons of the crystal we find that the Ising case is the good one. For the couplings of the 12 neighbors, and in this case, we prove that there is order at low temperature precisely when the spins of both kinds, taken together, percolate, no matter how small the concentration of the isotope 201 is. With the known value of the threshold, this covers natural mercury. The proof uses random permutations, with the nuclei 201 serving as fixed points in between. We prove also that when there are no empty places, the magnetization approaches its maximal value faster than any power of the temperature, with an exponent $3/5$. Moreover, the correlations are smaller than those of a classical model, with 4 states at the atoms 199, and 2 states at the atoms 201, and we compute the entropy of the mixture. By simulating the random permutations, still for the 12 neighbors, we estimate the ordering temperature to be $0.48J$ in the Ising case, and $0.19J$ in the planar one, with $J$ being the average coupling. As for $J$ itself, the line measured in 1957 by Reif suggests about 8 kHz, which is 2 times more than what free electrons would give. We show also that mercury is close to the point where the ferromagnet becomes a helix, or rather, with Ising spins, a sequence of domains which are disturbed by the random places, and we discuss what happens inside the superconductor.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Silver, cadmium and mercury are neighbors in the periodic table, and their nuclei make 3 different magnets. In silver all the nuclei have spin $1/2$, and they were cooled below 1 nanokelvin, see \cite{olo}, \cite{tcs}. In cadmium only 25\% of the nuclei have a spin, again $1/2$, at random places, and the problem is about percolation \cite{lcd}. In mercury we have 30\% of spins, but there is something new, because these spins are of 2 kinds: 16.87\% of the atoms are of type 199, with spin $1/2$, and 13.18\% are of type 201, with spin $3/2$. Moreover, mercury was the first known superconductor.

The nuclei 201 are not round, so they feel the electric field of the crystal. As we will see, well below 1 millikelvin only 2 of their 4 states are left. If these are the states $\pm3/2$, along the axis of the crystal, we have an Ising spin, which can only point along the axis. If these are the states $\pm1/2$, we have a spin which prefers the plane orthogonal to the axis. Which one of the 2 cases is the true one depends on the sign of the field gradient, that we could not find in the literature. We will compute it, by using density functional theory for all the 80 electrons, and we will find that the Ising case is the good one. This is however a computation, and not a measurement, so we will study both models.

Our first result is about the entropy, at temperatures which are small with respect to 1 millikelvin, but above those of the order. We denote by $c_1,c_2$ the concentrations of the isotopes 199 and 201, and by $J_R$ the coupling between 2 atoms 199, at distance given by the vector $R$:

\begin{main}
The entropy per atom, averaged over the places of the spins, is
$$S=(c_1+c_2)\ln2-\frac{\kappa_2}{2T^2}+\frac{\kappa_3}{3T^3}+O\left(\frac{1}{T^4}\right)$$
where $\kappa_2,\kappa_3$ depend on the concentrations and on the doublet only via the $4$ numbers $x_a=c_1+w_a^2c_2$ and $y=c_1+w_1w_2w_3c_2$, with $w_a$ being the moments of the nucleus $201$ in the $3$ directions, divided by those of the nucleus $199$.
\end{main}

Next, we have a comparison with classical models. In \cite{lcd} it was proved that ferromagnetic spins $1/2$ are less ordered than the Potts model with 4 states. Here we have a similar result for the mixture, and also a bound in the other sense:

\begin{main}
Assume that the couplings are ferromagnetic, and that the nuclei $201$ are in the states $\pm3/2$. Then for any places of the $2$ kinds of spins, the correlations of the components along the axis, without field, and the magnetization, in a field along the axis, are smaller than those of a classical model, having $4$ states at each atom $199$, and $2$ states at each atom $201$. At the atoms $201$, they are bigger than those of the Ising model on these atoms. For the states $\pm1/2$, and without field, the correlations are smaller than those of a Potts model with $4$ states at all the atoms.
\end{main}

Our main result is about the order. For the quantum ferromagnets with spin $1/2$ the existence of the order at low temperature is a difficult question, for which a proof was announced only recently \cite{oai}, and for the diluted ones it is open. For the mixture the situation is much better:

\begin{main}
Consider the couplings of the $12$ neighbors, let $p=c_1+c_2$ be the concentration of all the spins, and let $p_c\simeq0.1992$ be the percolation threshold for these neighbors.
\begin{enumerate}
\item For the states $\pm3/2$, with ferromagnetic couplings and with $c_2>0$, there is order at low temperature when $p>p_c$, and there is no order at any $T>0$ when $p\leq p_c$.

\item For the states $\pm1/2$ there is no order at any $T>0$ when $p<p_c$, for couplings of any signs, and also when $p=p_c$, for ferromagnetic couplings.
\end{enumerate}
\end{main}

The idea is that the nuclei 201 do not move, in the picture with random permutations, and so they can transmit the order from one to another, through the nuclei 199 between them. This works even when they are very rare. Natural mercury has $p=0.3005$, so there is order in the first case. In order to find the temperature, and in the second case, we will use simulations. For classical planar spins, the order above the threshold was proved in \cite{dga}.

We can say something more when there are no empty places, so when we mix only the isotopes 199 and 201. For the isotope 199 alone, the magnetization differs from the maximal one by a quantity of order $T^{3/2}$, according to the law of Bloch \cite{oab}. The nuclei 201 change this completely:

\begin{main}
For the couplings of the $12$ neighbors, supposed to be ferromagnetic, for the states $\pm3/2$, and with $c_1+c_2=1$ and $0<c_2<1$, the magnetization $m(T)$ satisfies at low temperature
$$e^{-CT^{-3/5}}\leq1-m(T)\leq e^{-cT^{-3/5}}$$
with $C>c>0$ depending only on $c_2$ and on the couplings.
\end{main}

This comes from the regions without nuclei 201, which are rare, and is a result about the true system, with many reversed spins, interacting with each other. For the proof, we use the entropy.

The place of mercury with respect to percolation is in fact quite special. The crystal has 6 neighbors at 3.005 \AA, and 6 neighbors at 3.470 \AA. The first ones form a cubic network, whose threshold is 0.3116, just above 0.3005. The second ones form triangular planes, whose threshold is $1/2$. So none of the 2 types of neighbors is enough for the order, but the 2 together can be. Also, the isotope 199 alone would not be enough.

As for the couplings themselves, they come from the electrons \cite{rki}, and as far as we know they have not been measured. However, the Knight shift of mercury is known, and is very big, namely $2.46\%$, and for free electrons this would give couplings of about 4 kHz. By using this theory we can also compute the resonance line, and we will see that the width found by Reif \cite{rei}, in his work on the superconductor, requires couplings which are about 2 times bigger. The same happens for cadmium. So we have about 8 kHz, with an error which is still big, and this is why we will express the temperatures in terms of the couplings. We will see also that a change of a few percent in the wavelength of the oscillation transforms the ferromagnet into a helix, and that mercury is close to this point.

The far couplings are more delicate, because they have different signs. By simulating classical spins, with all the couplings, we will see that when the crystal clearly prefers the ferromagnet this order survives, and with the wavelength found for cadmium the temperature is about the same. When the crystal prefers the helix there is a difference between the 2 models. In the planar model the helix seems to survive the random places. In the Ising model the nuclei 201 cannot turn, so we have instead a sequence of domains, up and down, with a period of 7 planes for free electrons, and these domains are disturbed by the random places, with the order becoming weaker when the size grows. Whether it disappears or not at big distances, we cannot say.

The paper is organized as follows. In section 1 we discuss the crystal and percolation, in section 2 the 2 kinds of spins, and in section 3 the sign of the field gradient. In section 4 we discuss the couplings, and in section 5 the entropy. In section 6 we prove the comparison theorems, and in section 7 the existence of the order. In section 8 we find the size of the magnetization at low temperature. In section 9 we find the ordering temperatures, by simulations, and in section 10 we add the far couplings. Finally, in section 11 we discuss superconductivity, and what an experiment could see.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful reading of a first version of this paper, which corrected several mistakes, and for his ideas on the proof of Theorem C, and on the magnons.

\section{The crystal and its 2 networks}

When mercury freezes its atoms form a rhombohedral lattice \cite{bar}. This is the usual form of the solid, called $\alpha$, and it is the only one that we will study. There is also a tetragonal form, called $\beta$, which is the stable one below about 79 K, but which appears only under pressure, with the first form surviving at low temperature otherwise \cite{swe}. In the $\alpha$ form the atoms are the points $ia_1+ja_2+ka_3$, with $i,j,k\in\mathbb Z$, where $a_1,a_2,a_3$ are 3 vectors of length $a=3.005$ \AA, making angles of $70.53^\circ$ with each other. We can think of it as a crystal of cubes, which were stretched along a diagonal. This diagonal, in the direction of $a_1+a_2+a_3$, is what we call the axis:

\begin{center}
\begin{tikzpicture}[scale=.98,x={(1cm,0cm)},y={(.38cm,.3cm)},z={(0cm,1cm)}]
\coordinate (O) at (0,0,0);\coordinate (A) at (2.0,0,2.24);\coordinate (B) at (-1.0,1.732,2.24);\coordinate (C) at (-1.0,-1.732,2.24);
\coordinate (AB) at (1.0,1.732,4.48);\coordinate (AC) at (1.0,-1.732,4.48);\coordinate (BC) at (-2.0,0,4.48);\coordinate (D) at (0,0,6.72);
\draw[gray,densely dotted,thick,->] (O)--(0,0,7.4) node[right] {axis};
\foreach \p/\q in {O/A,O/B,O/C,A/AB,A/AC,B/AB,B/BC,C/AC,C/BC,AB/D,AC/D,BC/D} \draw[magenta,very thick] (\p)--(\q);
\foreach \p/\q in {A/B,B/C,A/C,AB/AC,AC/BC,AB/BC} \draw[blue,thick,dashed] (\p)--(\q);
\foreach \p in {O,A,B,C,AB,AC,BC,D} \node[circle,fill=brown,inner sep=1.8pt] at (\p) {};
\node[magenta] at (1.35,0,1.0) {$J_1$};\node[blue] at (.85,-.6,2.0) {$J_2$};
\end{tikzpicture}

{\small The 2 types of neighbors, at 3.005 \AA\ (magenta), and at 3.470 \AA\ (blue).}
\end{center}

The close neighbors are the points $\pm a_i$, with coupling $J_1$, and the far ones are the points $\pm(a_i-a_j)$, with coupling $J_2$. The points $a_i-a_j$ are orthogonal to the axis, so the far neighbors are in the same plane, and the close ones are in the next planes. This is the opposite of cadmium, where the closest neighbors are those in the plane. The distance between the planes is $2.24$ \AA.

If only the topology of the network matters, as for percolation, we can assume that $a_1,a_2,a_3$ are orthogonal, and we have the following result:

\begin{proposition}
Assume that each atom has a spin with probability $p$, independently.
\begin{enumerate}
\item With the $6$ close neighbors, the network is the cubic one, and there is an infinite cluster of spins for $p>p_c$, and none for $p<p_c$, with $p_c\simeq0.3116$.

\item With the $6$ far neighbors, the network is a union of triangular planes, and the same holds, with $p_c=1/2$.

\item With the $12$ neighbors, the network is the face-centered cubic one, and the same holds, with $p_c\simeq0.1992$.
\end{enumerate}
\end{proposition}

\begin{proof}
The points $\pm a_i$ are the neighbors in $\mathbb Z^3$, which gives the first network, whose threshold is computed in \cite{wzz}, by simulations. The points $\pm(a_i-a_j)$ generate the plane $i+j+k=0$, where they are the 6 neighbors of a triangular lattice, and here the value $1/2$ is exact \cite{kes}. For the last assertion, the linear map $a_1\to(0,1,1)$, $a_2\to(1,0,1)$, $a_3\to(1,1,0)$ sends the 12 vectors to the 12 vectors of type $(0,\pm1,\pm1)$, $(\pm1,0,\pm1)$, $(\pm1,\pm1,0)$, which are the neighbors in the face-centered cubic lattice, and the threshold is computed in \cite{lmz}.
\end{proof}

With the concentrations in natural mercury the conclusions are as follows, with the numbers in the last 2 columns coming from the program {\tt perc.py}, on samples of $160^3$ atoms. These are the part of the spins which belong to the biggest cluster, and then the sum of the squares of the sizes of the other clusters, divided by the number of spins:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
spins&neighbors&concentration&threshold&biggest cluster&others\\
\hline
199, 201&6 close&0.3005&0.3116&0.005&330\\
\hline
199, 201&6 far&0.3005&0.5&0.000&9\\
\hline
199&12&0.1687&0.1992&0.001&33\\
\hline
201&12&0.1318&0.1992&0.000&8\\
\hline
199, 201&12&0.3005&0.1992&0.970&0.1\\
\hline
\end{tabular}
\end{center}

So we need the 2 types of neighbors, and the 2 types of spins. In the first case we are only $4\%$ below the threshold, and the clusters are already big. In the planes they are small, as in the following picture, for one plane:

\begin{center}
\begin{tikzpicture}[scale=1]
\foreach \p in {(0.47,0.00),(1.88,0.00),(2.82,0.00),(3.76,0.00),(4.23,0.00),(5.17,0.00),(6.58,0.00),(7.05,0.00),(7.52,0.00),(7.99,0.00),(9.40,0.00),(9.87,0.00),(10.34,0.00),(10.81,0.00),(11.75,0.00),(0.23,0.41),(0.70,0.41),(1.17,0.41),(2.11,0.41),(2.58,0.41),(3.05,0.41),(4.46,0.41),(5.40,0.41),(6.34,0.41),(6.81,0.41),(7.28,0.41),(8.22,0.41),(8.70,0.41),(9.16,0.41),(9.63,0.41),(10.10,0.41),(10.57,0.41),(11.04,0.41),(11.51,0.41),(0.47,0.81),(0.94,0.81),(1.41,0.81),(1.88,0.81),(2.35,0.81),(2.82,0.81),(3.76,0.81),(4.23,0.81),(4.70,0.81),(5.17,0.81),(5.64,0.81),(6.11,0.81),(7.05,0.81),(7.52,0.81),(8.46,0.81),(8.93,0.81),(9.40,0.81),(9.87,0.81),(10.81,0.81),(11.28,0.81),(1.65,1.22),(2.11,1.22),(2.58,1.22),(3.52,1.22),(3.99,1.22),(4.46,1.22),(4.93,1.22),(5.40,1.22),(6.34,1.22),(7.28,1.22),(8.70,1.22),(9.16,1.22),(9.63,1.22),(10.10,1.22),(10.57,1.22),(11.04,1.22),(11.51,1.22),(1.88,1.63),(2.35,1.63),(3.29,1.63),(3.76,1.63),(4.23,1.63),(4.70,1.63),(5.17,1.63),(5.64,1.63),(6.58,1.63),(7.99,1.63),(10.81,1.63),(11.28,1.63),(11.75,1.63),(0.70,2.04),(1.17,2.04),(1.65,2.04),(2.11,2.04),(3.52,2.04),(4.93,2.04),(6.34,2.04),(6.81,2.04),(7.28,2.04),(8.70,2.04),(9.16,2.04),(9.63,2.04),(10.10,2.04),(10.57,2.04),(11.04,2.04),(11.51,2.04),(11.98,2.04),(0.00,2.44),(2.35,2.44),(2.82,2.44),(3.29,2.44),(3.76,2.44),(4.70,2.44),(5.17,2.44),(6.11,2.44),(6.58,2.44),(8.46,2.44),(8.93,2.44),(10.81,2.44),(11.28,2.44),(11.75,2.44),(0.23,2.85),(0.70,2.85),(1.17,2.85),(1.65,2.85),(3.99,2.85),(4.93,2.85),(5.40,2.85),(6.34,2.85),(6.81,2.85),(7.28,2.85),(8.22,2.85),(8.70,2.85),(10.10,2.85),(10.57,2.85),(11.04,2.85),(11.51,2.85),(11.98,2.85),(0.00,3.26),(0.94,3.26),(1.41,3.26),(1.88,3.26),(2.35,3.26),(2.82,3.26),(3.29,3.26),(3.76,3.26),(4.70,3.26),(5.64,3.26),(7.05,3.26),(7.52,3.26),(7.99,3.26),(8.46,3.26),(8.93,3.26),(9.87,3.26),(10.34,3.26),(10.81,3.26),(11.28,3.26),(11.75,3.26)} \fill[brown!45] \p circle (.045);
\draw[gray,thick] (4.93,0.41)--(4.70,0.00) (5.88,0.41)--(5.64,0.00) (3.05,1.22)--(3.29,0.81) (7.75,1.22)--(7.99,0.81) (8.22,1.22)--(7.99,0.81) (8.22,1.22)--(7.75,1.22) (0.94,1.63)--(1.17,1.22) (1.41,1.63)--(1.17,1.22) (1.41,1.63)--(0.94,1.63) (2.82,1.63)--(3.05,1.22) (7.52,1.63)--(7.75,1.22) (8.46,1.63)--(8.22,1.22) (9.87,1.63)--(9.40,1.63) (10.34,1.63)--(9.87,1.63) (0.23,2.04)--(0.00,1.63) (2.58,2.04)--(2.82,1.63) (3.05,2.04)--(2.82,1.63) (3.05,2.04)--(2.58,2.04) (7.75,2.04)--(7.52,1.63) (0.47,2.44)--(0.23,2.04) (0.94,2.44)--(0.47,2.44) (4.23,2.44)--(4.46,2.04) (2.11,2.85)--(1.88,2.44) (5.88,2.85)--(5.64,2.44) (1.41,0.00)--(0.94,0.00) (6.11,0.00)--(5.64,0.00) (6.11,0.00)--(5.88,0.41) (8.93,0.00)--(8.46,0.00) (1.65,0.41)--(1.41,0.00) (3.52,0.41)--(3.29,0.00) (3.52,0.41)--(3.99,0.41) (3.52,0.41)--(3.29,0.81) (7.75,0.41)--(7.99,0.81) (11.98,0.41)--(11.75,0.81) (6.58,0.81)--(6.81,1.22) (0.23,1.22)--(0.00,1.63) (0.23,1.22)--(0.00,0.81) (0.70,1.22)--(1.17,1.22) (0.70,1.22)--(0.94,1.63) (0.70,1.22)--(0.23,1.22) (11.98,1.22)--(11.75,0.81) (0.47,1.63)--(0.00,1.63) (0.47,1.63)--(0.94,1.63) (0.47,1.63)--(0.23,2.04) (0.47,1.63)--(0.23,1.22) (0.47,1.63)--(0.70,1.22) (6.11,1.63)--(5.88,1.22) (7.05,1.63)--(6.81,1.22) (7.05,1.63)--(7.52,1.63) (8.93,1.63)--(8.46,1.63) (8.93,1.63)--(9.40,1.63) (3.99,2.04)--(4.46,2.04) (3.99,2.04)--(4.23,2.44) (5.40,2.04)--(5.64,2.44) (5.88,2.04)--(5.64,2.44) (5.88,2.04)--(6.11,1.63) (5.88,2.04)--(5.40,2.04) (8.22,2.04)--(8.46,1.63) (8.22,2.04)--(7.75,2.04) (1.41,2.44)--(0.94,2.44) (1.41,2.44)--(1.88,2.44) (7.52,2.44)--(7.75,2.04) (7.52,2.44)--(7.05,2.44) (7.99,2.44)--(7.75,2.04) (7.99,2.44)--(8.22,2.04) (7.99,2.44)--(7.52,2.44) (9.87,2.44)--(9.40,2.44) (10.34,2.44)--(9.87,2.44) (2.58,2.85)--(2.11,2.85) (2.58,2.85)--(3.05,2.85) (3.52,2.85)--(3.05,2.85) (4.46,2.85)--(4.23,2.44) (4.46,2.85)--(4.23,3.26) (7.75,2.85)--(7.52,2.44) (7.75,2.85)--(7.99,2.44) (9.16,2.85)--(9.40,2.44) (9.16,2.85)--(9.40,3.26) (9.63,2.85)--(9.40,2.44) (9.63,2.85)--(9.40,3.26) (9.63,2.85)--(9.87,2.44) (9.63,2.85)--(9.16,2.85) (6.11,3.26)--(5.88,2.85) (6.58,3.26)--(6.11,3.26);
\foreach \p in {(3.29,0.00),(4.70,0.00),(5.64,0.00),(11.28,0.00),(3.99,0.41),(4.93,0.41),(5.88,0.41),(3.29,0.81),(7.99,0.81),(11.75,0.81),(1.17,1.22),(3.05,1.22),(6.81,1.22),(7.75,1.22),(8.22,1.22),(0.00,1.63),(0.94,1.63),(1.41,1.63),(2.82,1.63),(7.52,1.63),(8.46,1.63),(9.40,1.63),(9.87,1.63),(10.34,1.63),(0.23,2.04),(2.58,2.04),(3.05,2.04),(4.46,2.04),(7.75,2.04),(0.47,2.44),(0.94,2.44),(1.88,2.44),(4.23,2.44),(5.64,2.44),(9.40,2.44),(2.11,2.85),(3.05,2.85),(5.88,2.85),(0.47,3.26),(4.23,3.26),(5.17,3.26),(9.40,3.26)} \fill[magenta] \p circle (.085);
\foreach \p in {(0.00,0.00),(0.94,0.00),(1.41,0.00),(2.35,0.00),(6.11,0.00),(8.46,0.00),(8.93,0.00),(1.65,0.41),(3.52,0.41),(7.75,0.41),(11.98,0.41),(0.00,0.81),(6.58,0.81),(10.34,0.81),(0.23,1.22),(0.70,1.22),(5.88,1.22),(11.98,1.22),(0.47,1.63),(6.11,1.63),(7.05,1.63),(8.93,1.63),(3.99,2.04),(5.40,2.04),(5.88,2.04),(8.22,2.04),(1.41,2.44),(7.05,2.44),(7.52,2.44),(7.99,2.44),(9.87,2.44),(10.34,2.44),(2.58,2.85),(3.52,2.85),(4.46,2.85),(7.75,2.85),(9.16,2.85),(9.63,2.85),(6.11,3.26),(6.58,3.26)} \fill[blue] \p ++(-.08,-.08) rectangle ++(.16,.16);
\end{tikzpicture}

{\small The nuclei 199 (magenta) and 201 (blue) in one plane, with the bonds between far neighbors.}
\end{center}

We can now prove the second assertion in Theorem C. Our result is quite general, and says that quantum mechanics cannot produce an order when the clusters are finite:

\begin{theorem}
Consider spins at random places, with couplings of finite range, of any signs, and with an energy which does not change when reversing all the spins. When all the clusters formed by the couplings are finite, there is no order at any $T>0$, in the sense that the average magnetization, in a uniform or staggered field $h$, goes to $0$ with $h$.
\end{theorem}

\begin{proof}
The magnetization $m_x(h)$ at an atom $x$ depends only on the cluster $C_x$ of this atom, which is finite. For a finite system at $T>0$ this is a continuous function of $h$, which vanishes at $h=0$, by reversing the spins. So $m_x(h)\to0$ for any places of the spins, and since these functions are bounded, their average over the places goes to 0 too, by dominated convergence.
\end{proof}

In the same way, at $h=0$ the correlation of 2 spins belonging to different clusters is 0, so the average correlation goes to 0 with the distance.

In particular, for natural mercury the couplings $J_1$ alone give no order, and the couplings $J_2$ alone give no order either. The same happens with both couplings, if we remove the isotope 201. The thresholds $0.3116$ and $0.1992$ are of course numerical values, coming from simulations.

\section{The 2 isotopes at low temperature}

The magnetic moments of the nuclei 199 and 201 are $0.5059$ and $-0.5602$, in nuclear magnetons \cite{sto}. For the spins $1/2$ and $3/2$ this gives the quotient
$$r=\frac{0.5602/(3/2)}{0.5059/(1/2)}=0.3691$$
with the sign being the opposite one. The Knight shifts of the 2 isotopes were found to be equal, up to $0.1\%$ \cite{wei}, in the liquid metal, and we assume that the same holds in the crystal, so that the coupling to the electrons is proportional to these moments. Thus, if $J_R$ is the coupling between 2 nuclei 199, then this is $-rJ_R$ for the pairs 199-201, and $r^2J_R$ for the pairs 201-201. We neglect the usual magnetic forces between nuclei, which are of $0.15$ kHz for the close neighbors, so about 50 times smaller than what we will find for $J_1,J_2$.

There is one more term for the nuclei 201. By symmetry the electric field gradient is invariant under the rotations around the axis, so with $z$ being the axis the energy is
$$H_Q=\frac{\Delta}{2}\left(\frac{5}{4}-I_z^2\right)$$
with the states $\pm3/2$ having energy $-\Delta/2$, and $\pm1/2$ having energy $\Delta/2$. The interaction was measured in the metal, for an excited state of the nucleus 199, and found to be $210\pm20$ MHz \cite{hsh}. In the same paper the quotient between this nucleus and 201 is found to be $1.82\pm0.12$, by using HgCl$_2$. So we have about 115 MHz for the nucleus 201, and the splitting $|\Delta|$ is half of this, meaning
$$|\Delta|\simeq58\ {\rm MHz}\simeq2.8\ {\rm mK}$$
but this method does not give the sign of $\Delta$, as explained in \cite{hsh}. We have then the following result:

\begin{theorem}
At temperatures $T\ll|\Delta|$, and with $|J_R|\ll|\Delta|$, each nucleus $201$ becomes a spin $1/2$, denoted $T_i$. By reversing suitably some of its components, the energy of the pairs is
$$J_R\sum_aw_{ia}w_{ja}S_i^aS_j^a$$
with $w_i=(1,1,1)$ for the nuclei $199$, and with the following values for the nuclei $201$,
$$w=(0,0,3r)\quad,\quad w=(2r,2r,-r)$$
when the lowest states are $\pm3/2$, respectively $\pm1/2$. The corrections are of order $J_RJ_{R'}/\Delta$, with $R,R'$ being $2$ pairs having a common atom, or equal.
\end{theorem}

\begin{proof}
On the states $\pm3/2$ the operators $I_x,I_y$ vanish, because they change $I_z$ by 1, and $I_z=3T_z$. On the states $\pm1/2$ we have $I_z=T_z$, and $I_x\pm iI_y=2(T_x\pm iT_y)$, since the coefficient is $\sqrt{(3/2)(5/2)+1/4}=2$. By multiplying by $-r$, this gives the vectors $(0,0,-3r)$ and $(-2r,-2r,-r)$. In the first case we can change the sign of $T_z$, by conjugating with $\sigma_x$. In the second case, by conjugating with $\sigma_z$ we change the signs of $T_x,T_y$, and we obtain $(2r,2r,-r)$. The 3 signs cannot be changed at the same time, because this is not a rotation. Finally, the terms going to the other 2 states contribute at the second order, with $\Delta$ as denominator, and with 2 pairs containing the same nucleus 201.
\end{proof}

We should mention that for having only 2 states the temperature must be well below 1 mK. At 1 mK a nucleus 201 is still in one of the upper states with probability $6\%$.

We call these 2 models the Ising model of mercury, and the planar one. Numerically we have $3r=1.107$, so in the first case all the couplings along the axis are almost the same, for the 3 types of pairs. In the second case the biggest number is $2r=0.738$, and the third component has the wrong sign for the pairs 199-201, so it competes with the other 2 components:

\begin{center}
\begin{tikzpicture}[scale=.95]
\draw[thick] (0,1.5)--(1.6,1.5);\node at (.8,1.95) {\small spin 3/2};\node at (.8,1.1) {\small 4 states};
\draw[gray,dashed] (1.6,1.5)--(2.6,2.4) (1.6,1.5)--(2.6,.6);
\draw[blue,very thick] (2.6,2.4)--(4.2,2.4) node[right] {\small $\pm1/2$};\draw[magenta,very thick] (2.6,.6)--(4.2,.6) node[right] {\small $\pm3/2$};
\draw[<->] (3.4,.7)--(3.4,2.3) node[midway,right] {\small 2.8 mK};
\draw[magenta,very thick,<->] (5.9,0)--(5.9,1.2);\node at (3.4,-.1) {\small Ising model, $\Delta>0$};
\begin{scope}[xshift=8cm]
\draw[thick] (0,1.5)--(1.6,1.5);\node at (.8,1.95) {\small spin 3/2};\node at (.8,1.1) {\small 4 states};
\draw[gray,dashed] (1.6,1.5)--(2.6,2.4) (1.6,1.5)--(2.6,.6);
\draw[magenta,very thick] (2.6,2.4)--(4.2,2.4) node[right] {\small $\pm3/2$};\draw[blue,very thick] (2.6,.6)--(4.2,.6) node[right] {\small $\pm1/2$};
\draw[<->] (3.4,.7)--(3.4,2.3) node[midway,right] {\small 2.8 mK};
\draw[blue,very thick] (6.1,.6) ellipse (.7 and .22);\draw[blue,thick,->] (6.1,.6)--(6.75,.6);\node at (3.4,-.1) {\small planar model, $\Delta<0$};
\end{scope}
\end{tikzpicture}

{\small The states of the nucleus 201 in the crystal, with the axis being vertical in the pictures on the right.}
\end{center}

How to decide between the 2 models? In a small magnetic field $B$, making an angle $\theta$ with the axis, the lowest doublet splits, with the following distance, $\mu=0.5059$ nuclear magnetons being the moment of the nucleus 199:
$$2\mu B\cdot3r|\cos\theta|\quad,\quad2\mu B\cdot r\sqrt{\cos^2\theta+4\sin^2\theta}$$

The resonance between these 2 states is however not visible for the states $\pm3/2$, because the radio waves can only change $I_z$ by 1. So, it is better to look at the susceptibility, for a single crystal, with the field along the axis, and then orthogonal to it:

\begin{proposition}
With $u=\tanh(\Delta/2T)$, the susceptibilities of a nucleus $201$ along the axis, and in the orthogonal plane, neglecting its couplings, are
$$\chi_\parallel=\frac{4r^2\mu^2}{T}\left(\frac{5}{4}+u\right)\quad,\quad\chi_\perp=4r^2\mu^2\left(\frac{1-u}{2T}+\frac{3u}{2\Delta}\right)$$
so their difference is given by the following formula, and has at any temperature the sign of $\Delta$:
$$\chi_\parallel-\chi_\perp=\frac{3r^2\mu^2}{T}\left(1+2u-\frac{2Tu}{\Delta}\right)$$
Thus the biggest one is $\chi_\parallel$ in the Ising model, and $\chi_\perp$ in the planar one.
\end{proposition}

\begin{proof}
The moment along a direction $a$ is $2r\mu I_a$, up to a sign. In the axis direction the states are not changed by the field, so we have $\chi_\parallel=4r^2\mu^2<I_z^2>/T$, and the states $\pm3/2$ have together probability $(1+u)/2$, which gives $<I_z^2>=5/4+u$. In the orthogonal direction, the first term comes from the states $\pm1/2$, having together probability $(1-u)/2$, and with the matrix coefficient of $I_x$ between them being 1. The second term comes from the 2 transitions between $\pm1/2$ and $\pm3/2$, with matrix coefficients $\sqrt{3}/2$, and with difference of probabilities $u/2$. The formula for the difference follows. For $\Delta>0$ this is positive, because with $x=\Delta/2T$ we have $u<x$. For $\Delta<0$, with $y=-x$, we must check that $\tanh y>y/(1+2y)$, and this is the same as $e^{2y}(1+y)>1+3y$, which follows from $e^{2y}>1+2y$.
\end{proof}

The nuclei 199 have the same susceptibility in all the directions, as long as the couplings can be neglected, so they do not contribute to the difference $\chi_\parallel-\chi_\perp$, whose sign decides between the 2 models. As far as we know this was not measured. The other way is a computation, that we will do now.

\section{The sign of the field gradient}

The energy $H_Q$ comes from the electric field gradient at the nucleus. This is the second derivative $V_{zz}$ of the electric potential, in the direction of the axis, without the contribution of the nucleus itself. With $Q$ being the quadrupole moment, the general formula for the spin $3/2$ is
$$H_Q=\frac{eQV_{zz}}{12}\left(3I_z^2-\frac{15}{4}\right)$$
and by comparing with the formula in the previous section we have $\Delta=-eQV_{zz}/2$. For the nucleus 201 the quadrupole moment is known, and is positive, $Q=0.387\pm0.006$ barns \cite{bie}. Thus:

\begin{proposition}
We have the Ising model when $V_{zz}<0$, and the planar one when $V_{zz}>0$. The splitting which was measured corresponds to $|V_{zz}|\simeq12\cdot10^{21}$ {\rm V/m}$^2$.
\end{proposition}

\begin{proof}
For $V_{zz}<0$ we have $\Delta>0$, so the lowest states are $\pm3/2$, and for $V_{zz}>0$ they are $\pm1/2$. Regarding the size, we divide $115$ MHz, multiplied by the Planck constant, by $eQ$. For the excited nucleus 199, with 210 MHz and with $Q=0.674\pm0.017$ barns \cite{hsa}, we obtain $13\cdot10^{21}$ V/m$^2$, which is the same, up to the errors. There is one more determination, from the isotope 206, which gives $(14.3\pm1.0)\cdot10^{21}$ V/m$^2$ \cite{fbk}.
\end{proof}

What about the sign? A first idea is to look at the ions only, as points of charge 2 in a uniform background. For mercury the lattice sum is positive, and for zinc and cadmium, whose crystals are hexagonal, it is negative. This is because in zinc and cadmium the planes are far from each other, compared to a packing of spheres, while in mercury they are too close. Indeed, a rhombohedral crystal with angle $60^\circ$ is the usual face-centered cubic one, and we get mercury by compressing it along the axis. But the ions give only a small part of the gradient. The main part comes from the electrons on the atom itself, which in most of the metals wins, and has the opposite sign \cite{rkr}. So we can expect $V_{zz}<0$ for mercury.

In order to be sure, we must compute the electrons of the crystal. The methods for doing this are well-known, and work well for the hexagonal metals \cite{bsd}. The program {\tt elk\_gradient.py} uses the code Elk \cite{elk}, version 9.2.12, with all the electrons, and with the functional of \cite{pbe}. Here are the results, in units of $10^{21}$ V/m$^2$, with those for zinc and cadmium being there as tests, and with the measured sizes for them being taken from \cite{cam}:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&ions only&all electrons&measured\\
\hline
zinc&$-0.15$&$3.7$&$3.5$\\
\hline
cadmium&$-0.11$&$7.0$&$6.5$\\
\hline
mercury&$0.09$&$-15$&$\pm12$, $\pm14.3$\\
\hline
\end{tabular}
\end{center}

For cadmium the sign was measured, by using the electrons emitted by radioactive nuclei, and is positive \cite{rrk}. There is also a measurement for nuclei of mercury in a crystal of zinc, which gives $+15.2\pm1.8$ in the same units \cite{krf}. So these nuclei see a positive gradient in a crystal with the planes far from each other, as expected.

For mercury we made 10 computations, by changing the number of momenta from $8^3$ to $20^3$, the size of the basis, the functional, the lattice constants, taken at 5 K or at 78 K from \cite{bar}, and by adding the spin-orbit coupling. The results are all between $-14.3$ and $-15.4$. In order to see that the sign is not an accident, we can also change the angle $\alpha$ between the vectors $a_i$, at constant volume, as done by {\tt angle\_scan.py}, starting with the cubic crystal, where the gradient must vanish, by symmetry:

\begin{center}
\begin{tikzpicture}[xscale=.62,yscale=.125]
\fill[gray!20] (0,-14.3) rectangle (16.6,-12);\fill[gray!20] (0,12) rectangle (16.6,14.3);
\draw[->] (0,0)--(17.2,0) node[right] {$\alpha$};\draw[->] (0,-18)--(0,16) node[right] {\small $V_{zz}$ ($10^{21}$ V/m$^2$)};
\foreach \x/\l in {4/64,8/68,12/72,16/76} \draw (\x,.4)--(\x,-.4) node[above=4pt] {\small $\l^\circ$};
\foreach \y in {-15,-10,-5,5,10} \draw (.1,\y)--(-.1,\y) node[left] {\small $\y$};
\draw[brown,thick,densely dotted] (10.74,-17.5)--(10.74,14) node[above] {\small mercury};
\draw[magenta,very thick] plot[smooth] coordinates {(0,0) (2,-5.38) (4,-9.10) (6,-11.89) (8,-13.66) (10,-14.49) (12,-15.54) (14,-15.36) (16,-13.83)};
\foreach \p in {(0,0),(2,-5.38),(4,-9.10),(6,-11.89),(8,-13.66),(10,-14.49),(12,-15.54),(14,-15.36),(16,-13.83)} \fill[magenta] \p ellipse (.1 and .36);
\node[gray,right] at (16.7,13.1) {\small measured};\node[gray,right] at (16.7,-13.1) {\small measured};
\end{tikzpicture}

{\small The gradient for the rhombohedral crystals, starting with the cubic one, at $60^\circ$. The measurement gives the size, not the sign.}
\end{center}

The gradient is negative all the way, and big. Its size is about 20\% above the first measured one, and 5\% above the second one, compared with 6\% to 8\% for zinc and cadmium, and a part of this can come from the motion of the atoms, which we neglected. But for changing the sign we would need an error of 100\%. So, according to this computation, the lowest states are $\pm3/2$, and the Ising model is the good one for mercury.

We will keep however the planar model in what follows, for 2 reasons. First, a computation is not a measurement, and the susceptibilities in Proposition 2.2 would give a direct proof. And second, the 2 models have the same atoms, at the same places, with the same couplings, so by comparing them we can see what the shape of the spins does to the order.

\section{Couplings, helix and line width}

The couplings come from the electrons, and for free electrons the theory of Ruderman and Kittel \cite{rki} gives the following formula, with $n=2$ electrons for each atom, $E_F$ being their energy, and $A$ being the hyperfine coupling, meaning that the energy between a nucleus and an electron on the same atom is $AS\cdot s$:
$$J(r)=\frac{9\pi n^2A^2}{4E_F}\,F(2k_Fr)\quad,\quad F(x)=\frac{x\cos x-\sin x}{x^4}$$

The number $A$ can be found from the Knight shift. This was measured by Reif in the solid, with the result $K=2.46\pm0.05\%$ \cite{rei}. Since $K$ is $A$ times the polarization of the electrons in a unit field, divided by the energy of the nucleus, we obtain $A/k_B\simeq0.74$ K, and the first factor in $J(r)$ is about 4.0 MHz.

In order to check the normalization, we can add all the couplings. When all the nuclei are parallel, the electrons gain by this formula the energy $DA^2/32$ for each nucleus, with $D=3n/2E_F$ being their density of states, provided that we replace the sum by an integral over the whole space, because $\int_0^\infty x^2F(x)dx=-1$. This is what one finds directly too, by displacing the energies of the electrons of the 2 spins by $\pm A/4$. For the true sum, over the crystal and with the damping below, the energy is smaller, for instance by a factor of 2.3 for $\lambda=1.038$.

In a true metal there are some changes. As in \cite{lcd}, we replace $k_F$ by $\lambda k_F$, with $\lambda$ close to 1, and we multiply by $e^{-(r-a)/\mu}$, with $\mu=18$ \AA, which are just parameters. We also multiply everything by a number $\nu$, with $\nu=1$ for free electrons. For cadmium the echo gives $\lambda=1.038\pm0.007$, and $\nu$ between 2 and 3, depending on the value of the Knight shift, which is $0.35\%$ or $0.43\%$ according to the temperature \cite{bba}. For mercury we have the following values, at $\nu=1$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
distance (\AA)&3.005&3.470&4.590&4.907&5.754\\
\hline
number of neighbors&6&6&6&6&12\\
\hline
$J$ (kHz), for $\lambda=1$&$-3.2$&$-4.5$&1.9&0.9&$-0.9$\\
\hline
$J$ (kHz), for $\lambda=1.038$&$-4.5$&$-3.6$&1.4&0.2&$-0.6$\\
\hline
\end{tabular}
\end{center}

The number $J_1$ is sensitive to $\lambda$, because the oscillation changes sign not far from 3 \AA, as one can see in the picture below. But the average $(J_1+J_2)/2$ is quite stable, at about $-4$ kHz, and we will see later that this average is what matters for the ordering temperature:

\begin{center}
\begin{tikzpicture}
\draw[->] (0,0)--(5.9,0) node[right] {$r$};\draw[->] (0,-2.4)--(0,1.7) node[right] {$J$ (kHz)};
\foreach \x/\l in {.5/3,1.5/4,2.5/5,3.5/6,4.5/7,5.5/8} \draw (\x,.05)--(\x,-.05) node[below] {\small $\l$};
\foreach \y/\l in {-20/-5,-10/-2.5,10/2.5} \draw (.05,{\y/10})--(-.05,{\y/10}) node[left] {\small $\l$};
\draw[blue,thick,dashed] plot[smooth] coordinates {(0.20,1.42) (0.30,0.32) (0.40,-0.58) (0.50,-1.26) (0.60,-1.73) (0.70,-1.98) (0.80,-2.04) (0.90,-1.95) (1.00,-1.73) (1.10,-1.43) (1.20,-1.07) (1.30,-0.70) (1.40,-0.33) (1.50,0.01) (1.65,0.41) (1.80,0.67) (1.95,0.77) (2.10,0.73) (2.25,0.59) (2.40,0.39) (2.55,0.16) (2.70,-0.06) (2.85,-0.22) (3.00,-0.33) (3.15,-0.36) (3.30,-0.34) (3.45,-0.26) (3.60,-0.16) (3.75,-0.05) (3.90,0.06) (4.05,0.14) (4.20,0.18) (4.35,0.19) (4.50,0.17) (4.65,0.13) (4.80,0.07) (4.95,0.01) (5.10,-0.05) (5.25,-0.09) (5.40,-0.11)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.20,0.29) (0.30,-0.64) (0.40,-1.33) (0.50,-1.78) (0.60,-2.02) (0.70,-2.05) (0.80,-1.92) (0.90,-1.67) (1.00,-1.33) (1.10,-0.94) (1.20,-0.55) (1.30,-0.18) (1.40,0.15) (1.50,0.42) (1.65,0.68) (1.80,0.78) (1.95,0.73) (2.10,0.57) (2.25,0.34) (2.40,0.10) (2.55,-0.11) (2.70,-0.27) (2.85,-0.35) (3.00,-0.36) (3.15,-0.31) (3.30,-0.22) (3.45,-0.10) (3.60,0.01) (3.75,0.11) (3.90,0.17) (4.05,0.20) (4.20,0.19) (4.35,0.15) (4.50,0.09) (4.65,0.02) (4.80,-0.04) (4.95,-0.09) (5.10,-0.11) (5.25,-0.12) (5.40,-0.10)};
\foreach \p in {(.5,-1.29),(.97,-1.81),(2.09,.74),(2.41,.37),(3.25,-.35)} \fill[blue] \p circle (.055);
\foreach \p in {(.5,-1.80),(.97,-1.44),(2.09,.58),(2.41,.09),(3.25,-.25)} \fill[magenta] \p circle (.06);
\node[blue] at (3.35,.75) {\small $\lambda=1$};\node[magenta] at (2.0,-1.3) {\small $\lambda=1.038$};
\end{tikzpicture}

{\small The couplings of mercury at $\nu=1$, with the points being the neighbors, and $r$ in \AA.}
\end{center}

The far couplings are important too. Let us consider a crystal with nuclei 199 only. For the values of $\lambda$ which are reasonable, the planes orthogonal to the axis are ferromagnetic, as we will see, and the question is what happens from one plane to another:

\begin{theorem}
For classical spins on the whole crystal, with the above couplings, let $j_n$ be the sum of the couplings of an atom with the $n$-th plane. Among the states where the planes are ferromagnetic, the minimal energy is attained for a helix along the axis, turning by the angle $\theta$ from a plane to the next one, with $\theta$ minimizing $\sum_{n\geq1}j_n\cos n\theta$. When this minimum is the minimum of the Fourier transform of the couplings, over all momenta, this helix has minimal energy among all the states. In particular the ferromagnet is not of minimal energy when $\sum_{n\geq1}n^2j_n>0$.
\end{theorem}

\begin{proof}
This is well-known, see \cite{lka}. For spins $v_x$ of length $1/2$ the energy is $\frac{1}{2}\sum_{xy}J_{xy}<v_x,v_y>$. By Fourier transform, this is at least $1/8$ times the minimum of $\widehat{J}(k)=\sum_RJ_R\cos<k,R>$, for each spin. Since the crystal has one atom per cell, the helix with momentum $k$ has exactly the energy $\widehat{J}(k)/8$, so the minimum is attained. For $k$ on the axis we have $\widehat{J}(k)=j_0+2\sum_{n\geq1}j_n\cos n\theta$, which gives the first 2 assertions. The last one comes from the expansion of this function at $\theta=0$.
\end{proof}

The program {\tt helix.py} computes the numbers $j_n$, with all the atoms up to 240 \AA. For $\mu=18$ \AA\ the ferromagnet has minimal energy, among the states with ferromagnetic planes, from $\lambda\simeq1.0282$ up to the last value that we tested, which is $1.1$, and below we have a helix. This value depends very little on the damping, going from $1.0275$ to $1.0285$ when $\mu$ goes from 12 to 30 \AA, and it becomes $1.0299$ when using the shape of the crystal at 5 K, instead of the one at 78 K, that we use here. Regarding the other states, the program {\tt couplings.py} computes the minimum of $\widehat{J}$ on a grid of $24^3$ momenta, and finds it on the axis for the 4 values of $\lambda$ that we tested, between $0.96$ and $1.08$. Here is the angle of the helix. The gray band is for the value of $\lambda$ found for cadmium, which is of course another metal:

\begin{center}
\begin{tikzpicture}[xscale=95,yscale=.05]
\fill[gray!25] (1.031,0) rectangle (1.045,66);
\draw[->] (.975,0)--(1.062,0) node[right] {$\lambda$};\draw[->] (.975,0)--(.975,72) node[right] {$\theta$};
\foreach \x in {.98,1,1.02,1.04} \draw (\x,1.2)--(\x,-1.2) node[below] {\small $\x$};
\foreach \y in {20,40,60} \draw (.9757,\y)--(.9743,\y) node[left] {\small $\y^\circ$};
\draw[magenta,very thick] plot[smooth] coordinates {(.98,59.3) (.985,58) (.99,56.3) (.995,54.3) (1,51.9) (1.005,49) (1.01,45.2) (1.0125,43) (1.015,40.4) (1.0175,37.3) (1.02,33.6) (1.022,30) (1.024,25.4) (1.0255,20.8) (1.0265,16.8) (1.0275,10.8) (1.0281,3.4) (1.0282,0)};
\draw[magenta,very thick] (1.0282,0)--(1.057,0);
\node at (.996,22) {\small helix};\node at (1.047,16) {\small ferromagnet};
\end{tikzpicture}

{\small The angle between consecutive planes, for the full crystal of nuclei 199.}
\end{center}

So mercury is close to the limit between the 2 states, and we cannot say on which side. In what follows we will study the ferromagnet, with the couplings $J_1,J_2<0$ of the 12 neighbors, and we will add the far couplings in section 10.

Let us compare now with what was measured. In a small magnetic field Reif found that the line of the nuclei 199 has a width of $3.2$ kHz between the points of maximal slope, and he computed that the magnetic forces can only explain $0.28$ kHz \cite{rei}. He attributed the difference to the couplings $J$. Here the temperature is 4.2 K, and all the 4 states of the nuclei 201 count. We have:

\begin{proposition}
Assume that the nuclei $199$ are coupled only to the nuclei $201$, whose states do not change during the measurement, and that $J_R\ll\mu B\ll|\Delta|\ll T$. For a field making the angle $\theta$ with the axis, the signal is
$$G(t)=\prod_{R\neq0}\left(1-c_2+\frac{c_2}{2}\cos(2\pi rJ_Rf_1t)+\frac{c_2}{2}\cos(2\pi rJ_Rf_2t)\right)$$
with $f_1=\frac{3}{2}|\cos\theta|$ and $f_2=\frac{1}{2}\sqrt{\cos^2\theta+4\sin^2\theta}$, and with $J_R$ in frequency units.
\end{proposition}

\begin{proof}
In each doublet the field gives 2 states, where the average of the component of $I$ along the field is $\pm f_1$, respectively $\pm f_2$, as one can see from the previous section. At high temperature the 4 states have probability $1/4$ each. Such a state changes the frequency of a neighbor 199 by $\pm rJ_Rf_i$, and the other terms of the coupling do not matter, since they do not conserve the energy. By averaging over the 4 states, and then over the places, which are independent, we obtain the result, as for the echo in \cite{lcd}.
\end{proof}

The average of $f_i^2$ over the directions is $3/4$ in both cases, while for a free spin $3/2$ it would be $5/4$. So the electric field makes the line narrower. The couplings between the nuclei 199 must be taken into account too. They commute with the total spin of these nuclei, so they do not change the second moment of the line, but they average the frequencies. In order to see this we use random samples of 48 and 64 atoms, with periodic boundary conditions, and with at most 15 nuclei 199. The program {\tt line.c} computes their signal, with and without these couplings, by applying the energy to random vectors, and {\tt line\_final.py} adds the difference to the above formula, together with the magnetic forces, and with the lifetime $T_1$, which is about 3 ms at 4.2 K, and which for free electrons is the good one for the width too. We obtain the following widths, in kHz, between the points of maximal slope:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
&$\nu=1$&$\nu=1.5$&$\nu=2$&$\nu=2.5$&$\nu=3$\\
\hline
$\lambda=1$, 48 atoms&$1.7\pm0.1$&$2.6\pm0.2$&$3.5\pm0.2$&$4.4\pm0.3$&$5.2\pm0.3$\\
\hline
$\lambda=1.038$, 48 atoms&$1.8\pm0.4$&$2.6\pm0.6$&$3.2\pm0.8$&$3.8\pm1.2$&$4.5\pm1.3$\\
\hline
$\lambda=1.038$, 64 atoms&$1.4\pm0.4$&$2.1\pm0.6$&$2.8\pm0.8$&$3.5\pm1.1$&$4.3\pm1.4$\\
\hline
\end{tabular}
\end{center}

The measured value is $3.2$ kHz, so we need $\nu\simeq2$. The errors are big, because the line is not a Gaussian, and the points of maximal slope are not well determined. The samples with more than 15 nuclei 199, which are neglected, contain 1\% of these nuclei for 48 atoms, and 9\% for 64 atoms:

\begin{center}
\begin{tikzpicture}[xscale=.5,yscale=2.6]
\draw[->] (-10.4,0)--(10.9,0) node[right] {\small kHz};
\foreach \x in {-10,-5,0,5,10} \draw (\x,.02)--(\x,-.02) node[below] {\small $\x$};
\draw[blue,thick,dashed] plot[smooth] coordinates {(-10.0,0.022) (-9.5,0.029) (-9.0,0.038) (-8.5,0.049) (-8.0,0.062) (-7.5,0.081) (-7.0,0.105) (-6.5,0.134) (-6.0,0.168) (-5.5,0.204) (-5.0,0.249) (-4.5,0.307) (-4.0,0.381) (-3.5,0.463) (-3.0,0.534) (-2.5,0.586) (-2.0,0.635) (-1.6,0.691) (-1.2,0.774) (-0.8,0.875) (-0.4,0.964) (0.0,1.000) (0.4,0.964) (0.8,0.875) (1.2,0.774) (1.6,0.691) (2.0,0.635) (2.5,0.586) (3.0,0.534) (3.5,0.463) (4.0,0.381) (4.5,0.307) (5.0,0.249) (5.5,0.204) (6.0,0.168) (6.5,0.134) (7.0,0.105) (7.5,0.081) (8.0,0.062) (8.5,0.049) (9.0,0.038) (9.5,0.029) (10.0,0.022)};
\draw[magenta,very thick] plot[smooth] coordinates {(-10.0,0.022) (-9.5,0.027) (-9.0,0.029) (-8.5,0.032) (-8.0,0.039) (-7.5,0.048) (-7.0,0.057) (-6.5,0.071) (-6.0,0.093) (-5.5,0.126) (-5.0,0.166) (-4.5,0.209) (-4.0,0.254) (-3.5,0.301) (-3.0,0.370) (-2.5,0.477) (-2.0,0.603) (-1.6,0.707) (-1.2,0.810) (-0.8,0.905) (-0.4,0.974) (0.0,1.000) (0.4,0.974) (0.8,0.905) (1.2,0.810) (1.6,0.707) (2.0,0.603) (2.5,0.477) (3.0,0.370) (3.5,0.301) (4.0,0.254) (4.5,0.209) (5.0,0.166) (5.5,0.126) (6.0,0.093) (6.5,0.071) (7.0,0.057) (7.5,0.048) (8.0,0.039) (8.5,0.032) (9.0,0.029) (9.5,0.027) (10.0,0.022)};
\draw[brown,thick,<->] (-1.6,.36)--(1.6,.36) node[midway,below] {\small 3.2};
\end{tikzpicture}

{\small The line for $\lambda=1.038$ and $\nu=2$, with the couplings between nuclei 199 (magenta), and without them (dashed).}
\end{center}

In conclusion, with our assumptions free electrons are not enough for explaining the experiment, and we need couplings which are about 2 times bigger, as for cadmium, where $\nu$ is between 2 and 3. So for the average $J=(|J_1|+|J_2|)/2$ we have about 8 kHz, and we will use as working range the values between 6 and 12 kHz. In temperature units, this is about $0.4$ $\mu$K, or between $0.3$ and $0.6$ $\mu$K. 

The width is however not the best quantity for finding the couplings. In a pure sample of nuclei 199, or one with empty places only, the couplings do not change the line at all, because they commute with the total spin. But when some static nuclei 201 are there, the moments of the line can be computed exactly:

\begin{theorem}
In the setting of Proposition $4.2$, and with the couplings between the nuclei $199$ taken into account, let $m_2,m_4$ be the second and the fourth moment of the line, averaged over the places and over the directions of the field. With $B=\sum_RJ_R^2$ and $C=\sum_RJ_R^4$ we have
$$m_2=\frac{3}{4}c_2r^2B\quad,\quad m_4=r^4\left(\frac{13}{16}c_2C+\frac{147}{80}c_2^2(B^2-C)\right)+\frac{3}{16}c_1c_2r^2\sum_{R\neq0}J_R^2\sum_{K\neq0,R}(J_K-J_{K-R})^2$$
so the quotient $m_4/m_2^2$ does not depend on $\nu$, and is of the form $\alpha+\beta c_1$, when changing $c_1$ at fixed $c_2$, with $\beta>0$ coming from the couplings $199$-$199$ only.
\end{theorem}

\begin{proof}
For $n$ spins with frequencies $b_i$ the energy is $H=\sum_ib_iS_i^z+\sum_{i<j}J_{ij}S_iS_j$, and at high temperature the moments $m_2,m_4$ are the square norms of the first and of the second commutator of $H$ with $M=\sum_iS_i^+$, divided by that of $M$, as in \cite{vve}. The commutators are
$$\sum_ib_iS_i^+\quad,\quad\sum_ib_i^2S_i^++\sum_{i<j}J_{ij}(b_i-b_j)(S_i^+S_j^z-S_i^zS_j^+)$$
and the terms are orthogonal, with square norms proportional to 1 for each spin, and to $1/2$ for each pair. So we have the following formulas:
$$m_2=\frac{1}{n}\sum_ib_i^2\quad,\quad m_4=\frac{1}{n}\sum_ib_i^4+\frac{1}{2n}\sum_{i<j}J_{ij}^2(b_i-b_j)^2$$
Here $b_i$ is a sum of terms $\pm rJ_Rf_1$, $\pm rJ_Rf_2$, coming from the nuclei 201. With $z=|\cos\theta|$ the average of $f_1^2,f_2^2$ is $\frac{1}{2}+\frac{3}{4}z^2$, and the average of this over $z$ is $3/4$, the average of its square is $49/80$, and the average of $f_1^4,f_2^4$ is $13/16$. By averaging over the places too, we obtain the result.
\end{proof}

The program {\tt moments.py} checks these formulas for 6 spins, and computes them for the crystal. For natural mercury the quotient $m_4/m_2^2$ is 8.4 for $\lambda=1$, and 8.3 for $\lambda=1.038$, while without the couplings 199-199 it would be 3.7, respectively 3.8. For a Gaussian this quotient is 3. So this is a clear signature of the couplings, which does not depend on their size. The size itself can be found from $m_2$. We should mention that the lifetime $T_1$ must be removed first from the signal, because a Lorentzian has no moments.

\section{Entropy of the mixed spins}

We compute now the entropy, for temperatures between the ordering temperature and $|\Delta|$, so when each nucleus is a spin $1/2$. As in \cite{lcd}, \cite{tcs}, we use an expansion in $1/T$, whose terms can be computed by counting bonds and triangles. We assume that $\sum_R|J_R|<\infty$, which is the case with the damping in the previous section, and as in \cite{tcs} the terms of the expansion are those for a finite sample, whose size goes then to infinity. We use $k_B=1$, and the notations of section 2:

\begin{theorem}
The entropy per atom, averaged over the places of the spins, is
$$S=(c_1+c_2)\ln2-\frac{\kappa_2}{2T^2}+\frac{\kappa_3}{3T^3}+O\left(\frac{1}{T^4}\right)$$
where with $x_a=c_1+w_a^2c_2$ and $y=c_1+w_1w_2w_3c_2$ we have
$$\kappa_2=\frac{x_1^2+x_2^2+x_3^2}{32}\sum_RJ_R^2$$
$$\kappa_3=\frac{x_1^3+x_2^3+x_3^3}{64}\sum_{R\neq R'}J_RJ_{R'}J_{R-R'}-\frac{3y^2}{64}\sum_RJ_R^3$$
with the sums being over the nonzero points of the lattice.
\end{theorem}

\begin{proof}
Each pair $ij$ has energy $\sigma_i\cdot A\sigma_j$, with $A$ diagonal, with entries $J_Rw_{ia}w_{ja}/4$. As explained in \cite{tcs}, a pair contributes with $Tr(A^2)$ at order 2, and with $-6\det A$ at order 3, and a triangle contributes with $6\,Tr(ABC)$. We must average over the places and the isotopes. In $Tr(A^2)$ each atom appears via $w_a^2$, whose average is $c_1+w_a^2c_2=x_a$, so we obtain $J_R^2\sum_ax_a^2/16$, and there is $1/2$ pair per atom for each vector $R$. In $\det A$ each atom appears via $w_1w_2w_3$, whose average is $y$, so we obtain $J_R^3y^2/64$. Finally, in $Tr(ABC)$ each atom belongs to 2 sides of the triangle, so it appears again via $w_a^2$, and this gives $JJ'J''\sum_ax_a^3/64$, with the sum over $R\neq R'$ counting each triangle 6 times per atom.
\end{proof}

Thus the mixture behaves at these orders as a crystal of identical spins, with concentrations $x_1,x_2,x_3$ in the 3 directions. For natural mercury these numbers are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
model&$x_1=x_2$&$x_3$&$y$&$x_1^2+x_2^2+x_3^2$\\
\hline
Ising&0.169&0.330&0.169&0.166\\
\hline
planar&0.240&0.187&0.142&0.151\\
\hline
\end{tabular}
\end{center}

In the Ising model the third direction is favored by a factor of 2, and in the planar model the other 2 directions are favored, by a smaller factor. These numbers give also the mean field theory, where for ferromagnetic couplings the ordering temperature is $\frac{x_a}{4}\sum_R|J_R|$, for the biggest $x_a$.

For the couplings of the 12 neighbors we have the following formulas, by counting the triangles:

\begin{proposition}
With the couplings $J_1,J_2$ only, we have
$$\kappa_2=\frac{3}{16}(x_1^2+x_2^2+x_3^2)(J_1^2+J_2^2)$$
$$\kappa_3=\frac{3}{16}(x_1^3+x_2^3+x_3^3)(3J_1^2J_2+J_2^3)-\frac{9}{32}y^2(J_1^3+J_2^3)$$
and there are no triangles having $3$ sides of the first type.
\end{proposition}

\begin{proof}
The first formula is clear. The triangles with 2 close sides and a far side are those formed by $0,a_i,a_j$, and their opposites, up to translations, so there are 6 of them per atom. Those with 3 far sides are the triangles of the planes, 2 per atom. We cannot have 3 close sides, because in the cubic network there are no triangles. Thus we have $\frac{6}{64}(6J_1^2J_2+2J_2^3)\sum_ax_a^3$, and $3$ bonds of each type per atom, which gives the result.
\end{proof}

For natural mercury, and with $J_1,J_2<0$ of the same order, as in the previous section, the triangles win over the bonds, as for silver and cadmium, and we have $\kappa_3<0$. Thus the entropy is smaller than what $\kappa_2$ alone would give. When $J_2/J_1$ is less than about $0.3$ the bonds win, because the cubic network has no triangles.

At very low temperature the 2 models are quite different. For the Ising one everything is explicit for the finite clusters, in the ferromagnetic case:

\begin{theorem}
Consider the Ising model, with $J_R\leq0$, on a finite cluster of $n$ spins, connected by the couplings. The number of states of minimal energy is
\begin{enumerate}
\item $n+1$, when all the spins are nuclei $199$,

\item $2$, when there is at least one nucleus $201$.
\end{enumerate}
In particular, one nucleus $201$ is enough for removing most of the entropy of its cluster.
\end{theorem}

\begin{proof}
The state with all the spins up minimizes the energy of each pair, so the states of minimal energy are those which minimize the energy of all the pairs. For a pair 199-199 this means to be symmetric under the exchange of the 2 spins. For the other pairs, this means to be in the span of the states where the 2 spins are both up, or both down. If all the spins are of type 199 we obtain the symmetric states, of dimension $n+1$. Otherwise, let us fix the values of the nuclei 201, which commute with the energy. Two such nuclei which are neighbors have the same value. Consider now the clusters formed by the nuclei 199 alone. In each of them the state is symmetric, and one of its spins has a neighbor 201, say up. A symmetric state where one spin is up is the state where all are up, and so all the neighbors 201 of this cluster are up. By connectivity, all the spins are up, or all are down.
\end{proof}

The same argument explains what happens with the magnons. When reversing a spin 199 in the ferromagnetic state, the exchanges move this reversed spin, but close to a nucleus 201 there is a price to be paid, equal to $3r|J_R|/2$. So, we have a random walk among obstacles, instead of the free one. For the isotope 199 alone, with $c_1=1$, this being now a crystal with one atom per cell, the law of Bloch announced in \cite{oab} applies directly, and gives a term in $T^{3/2}$. With a few nuclei 201 added, the reversed spins of small energy must live in big regions without obstacles, which are rare, as in the work of Donsker and Varadhan \cite{dva}. The precise result, for one reversed spin, is as follows:

\begin{theorem}
In the Ising model with $J_1,J_2<0$, and with $c_1+c_2=1$ and $0<c_2<1$, let $H_1$ be the energy operator of one reversed spin $199$, above the minimal energy, with all the nuclei $201$ being up. Then the average over the places of $Tr(e^{-H_1/T})$, divided by the number of atoms, is for big samples between
$$\exp(-C_1T^{-3/5})\quad,\quad\exp(-C_2T^{-3/5})$$
when $T$ is small, with $C_1>C_2>0$ depending only on $c_2,J_1,J_2$.
\end{theorem}

\begin{proof}
For a function $u$ on the atoms 199, extended by 0 to the atoms 201, we have
$$<H_1u,u>=\sum_{199-199}\frac{|J_{ij}|}{2}|u_i-u_j|^2+\sum_{199-201}\frac{3r|J_{ij}|}{2}|u_i|^2\geq\frac{|J_1|}{2}\sum_{(ij)}|u_i-u_j|^2$$
with the last sum being over the bonds of the cubic network, and because $3r>1$. Let us cut the crystal into boxes of side $L$, and forget the bonds between the boxes, which decreases the energy. If at least a part $c_2/2$ of the atoms of a box are of type 201, then $u$ vanishes there, so the variance of $u$ in the box is at least a constant times the square of its norm, and by the inequality of Poincar\'e the energy is at least $a/L^2$ in this box. The other boxes have probability at most $e^{-bL^3}$. So, the quantity in the statement is at most $e^{-a/L^2T}+e^{-bL^3}$.

In the other sense, a box has only atoms 199 with probability $c_1^{L^3}$, and by taking there for $u$ a product of sines, vanishing at the boundary, we obtain an energy of at most $C/L^2$. Since $Tr(e^{-H_1/T})\geq e^{-<H_1u,u>/T}$ for $u$ of norm 1, our quantity is at least $L^{-3}c_1^{L^3}e^{-C/L^2T}$. By choosing $L$ of order $T^{-1/5}$, both $L^3$ and $1/L^2T$ are of order $T^{-3/5}$, which gives the result.
\end{proof}

If the interactions between the magnons can be neglected, the number of reversed spins is thus of order $\exp(-CT^{-3/5})$, instead of $T^{3/2}$. We will prove in section 8 that this remains true for the magnetization, with all the interactions.

\section{Comparison with classical models}

We prove here Theorem B. All the couplings are ferromagnetic, $J_{ij}\leq0$, and there are no magnetic forces. We start with the Ising model of mercury. We denote by $\sigma_x$ the third Pauli matrix at the atom $x$, for both kinds of nuclei, and we set $g=3r=1.107$.

For the pairs 199-199 we use as in \cite{lcd}, \cite{tot} the exchange $P_{ij}$ of the 2 spins, and for the other pairs we use the projection $E_{ij}$ on the states where the 2 spins are equal. Up to an additive constant, the energy is then
$$H=-\sum_{199-199}\frac{|J_{ij}|}{2}P_{ij}-\sum_{199-201}\frac{g|J_{ij}|}{2}E_{ij}-\sum_{201-201}\frac{g^2|J_{ij}|}{2}E_{ij}$$
because $S_i^zS_j^z=(2E_{ij}-1)/4$. By expanding $e^{-H/T}$ we obtain random exchanges, and also random links, at the times of independent Poisson processes, with intensities given by the above coefficients, during a time $1/T$. The exchanges produce cycles, as in \cite{lcd}, with each nucleus 201 being a cycle by itself, and a link between $i,j$ at a certain time says that the 2 cycles which are there at that time must have the same sign:

\begin{center}
\begin{tikzpicture}[scale=.9]
\foreach \x in {0,1,2,5} \draw[gray!60] (\x,0)--(\x,3);
\draw[magenta,very thick] (0,0)--(0,1)--(1,1.3)--(1,2.1)--(2,2.4)--(2,3);
\draw[magenta,very thick] (1,0)--(1,1)--(0,1.3)--(0,3);
\draw[magenta,very thick] (2,0)--(2,2.1)--(1,2.4)--(1,3);
\draw[magenta,very thick] (5,0)--(5,3);
\foreach \x in {3,4} \draw[blue,very thick] (\x,0)--(\x,3);
\draw[brown,very thick,dashed] (2,.8)--(3,.8) (3,1.7)--(4,1.7);
\foreach \p in {(2,.8),(3,.8),(3,1.7),(4,1.7)} \fill[brown] \p circle (.07);
\foreach \x in {0,1,2,5} \node at (\x,-.35) {\small 199};\foreach \x in {3,4} \node at (\x,-.35) {\small 201};
\draw[->] (-.8,0)--(-.8,3) node[left] {\small time};
\end{tikzpicture}

{\small Exchanges and links. Here the first 3 spins form a cycle, which is linked to the next 2 spins.}
\end{center}

Let us call component a set of cycles which are connected by links. The trace gives a factor of 2 for each component, so the weight of a configuration is $2^{c}$, with $c$ being the number of components, and we have, with $\mathbb P$ being the resulting probability:
$$<\sigma_x\sigma_y>=\mathbb P(x\sim y)$$
with $x\sim y$ meaning that $x,y$ belong, at time 0, to the same component. We introduce now the first classical model that we need, which is a mixture of the Potts and Ising models:

\begin{definition}
The mixed Potts model has $4$ states at each atom $199$, namely pairs $(\varepsilon,\eta)$ of signs, and $2$ states at each atom $201$, namely signs $\varepsilon$. The energy is the sum of the following terms:
\begin{enumerate}
\item $-|J_{ij}|$, for each pair $199$-$199$ having the same state.

\item $-g|J_{ij}|/2$, for each pair $199$-$201$ having the same $\varepsilon$.

\item $-g^2|J_{ij}|/2$, for each pair $201$-$201$ having the same $\varepsilon$.
\end{enumerate}
\end{definition}

By adding a useless sign $\eta$ at the atoms 201, this becomes a model of Ashkin and Teller type, with couplings depending on the bond. As in the usual case \cite{fka}, and as in \cite{pve}, this model is described by open bonds. With $v_{ij}=e^{\beta_{ij}}-1$, where $-T\beta_{ij}$ are the above energies, a set of open bonds has weight $2^{k+k'}\prod v_{ij}$, with $k$ being the number of connected components, and $k'$ being the number of connected components of the atoms 199, when using only the bonds 199-199. We have the following result:

\begin{theorem}
In a field giving the energies $-h\sum_x\sigma_x$ and $-h\sum_x\varepsilon_x$, with $h\geq0$, we have
$$0\leq\,<\sigma_x>\,\leq\,<\varepsilon_x>_{\rm mixed\ Potts}$$
for any places of the spins. Also, for $h=0$ we have $0\leq\,<\sigma_x\sigma_y>\,\leq\,<\varepsilon_x\varepsilon_y>_{\rm mixed\ Potts}$.
\end{theorem}

\begin{proof}
We call open the bonds having at least one exchange, or one link. Let us fix everything outside a bond $(ij)$, and compute the probability for this bond to be open, divided by the probability to be closed. With $b=h/T$ and $l$ being the total length of the cycles of a component, divided by $1/T$, the weight of a component is $2\cosh(bl)$. When joining 2 components, of lengths $l,l'$, the weight is multiplied by
$$\frac{2\cosh(b(l+l'))}{4\cosh(bl)\cosh(bl')}=\frac{1+\tanh(bl)\tanh(bl')}{2}=\alpha\leq1$$
and when cutting a component, it is multiplied by the inverse of such a number, which is at most 2.

(1) For a pair 199-199, set $s=|J_{ij}|/2T$, so that $v_{ij}=e^{2s}-1$. Each exchange joins 2 cycles, or cuts a cycle, so it multiplies the weight by at most 2, and with $n$ exchanges the first one can be estimated better in 2 cases. Observe also that $\alpha$ increases with $l,l'$, so it is at most the same number $\alpha'$, computed with the numbers of atoms $m\geq l$ and $m'\geq l'$ of the 2 components formed by the other open bonds. If $i,j$ are not connected by the other open bonds, the first exchange joins 2 components, and gives at most $\alpha'$. If $i,j$ are connected, but not by using only the open bonds 199-199, then the first exchange joins 2 cycles, and gives at most 1. So, the quotient is at most
$$\sum_{n\geq1}\frac{s^n}{n!}\,2^{n-1}\alpha'=\frac{\alpha' v_{ij}}{2}\quad,\quad\sum_{n\geq1}\frac{s^n}{n!}\,2^{n-1}=\frac{v_{ij}}{2}\quad,\quad\sum_{n\geq1}\frac{s^n}{n!}\,2^n=v_{ij}$$
in these 2 cases, and in the remaining one, where $i,j$ are connected by open bonds 199-199.

(2) For the other pairs, each link joins 2 components, or does nothing, so it multiplies the weight by at most 1, and the first one gives at most $\alpha'$ when $i,j$ are not connected by the other open bonds. So, with $s$ being now the intensity of the links divided by $T$, we have $v_{ij}=e^s-1$, and the quotient is at most $\alpha'v_{ij}$ when $i,j$ are not connected by the other open bonds, and at most $v_{ij}$ when they are.

In the mixed Potts model with field the components have weight $2\cosh(bm)$, with $m$ being the number of atoms, and there is a factor of 2 for each of the $k'$ components. So the quotients are exactly the bounds found above, and the quotients for mercury are smaller. Moreover, the quotients of the mixed Potts model increase when opening other bonds. Thus the open bonds of the 2 models can be compared, exactly as in \cite{lcd}, by updating them one by one, see \cite{gri}. Since $<\sigma_x>$ is the average of $\tanh(bl)$, and $<\varepsilon_x>$ is the average of $\tanh(bm)$, this gives the first assertion, and the second one is proved in the same way, at $b=0$.
\end{proof}

In the case where there are no nuclei 201 this is the result in \cite{lcd}, and what is new is that we must follow 2 types of connections at the same time. For random cycles and related pictures, in general, we refer to \cite{uel}. Mixtures of Ising spins and quantum spins were studied before, see for instance \cite{sja} for some planar lattices where everything can be computed. In the other sense now, we can simply forget about the nuclei 199:

\begin{theorem}
With the same assumptions, for the nuclei $201$ we have
$$<\sigma_x>\,\geq\,<\sigma_x>_{\rm Ising}\quad,\quad<\sigma_x\sigma_y>\,\geq\,<\sigma_x\sigma_y>_{\rm Ising}$$
with on the right the Ising model on the atoms $201$ only, with energies $-g^2|J_{ij}|\sigma_i\sigma_j/4$, and with the same field $h$, taken to be $0$ in the second formula.
\end{theorem}

\begin{proof}
Let us fix all the exchanges. The cycles are then fixed too, and what remains random are their signs, and the links. If a pair $i,j$ contributes with links of intensity $a$, and 2 cycles are at $i,j$ during a time $t$, then the probability of having no forbidden link is 1 if the signs are equal, and $e^{-at}$ if not. So the signs of the cycles form an Ising model, with ferromagnetic couplings, and with a field $hl$ for a cycle of length $l$. According to Griffiths \cite{grf}, the magnetization and the correlations decrease when removing couplings. By removing those between nuclei 199 and 201 we are left, for the nuclei 201, with the model in the statement. This holds for any exchanges, and so on average too.
\end{proof}

As a first consequence, there is order at low temperature when $c_2>p_c$, because this is known for the diluted Ising model, see \cite{acn}. But for natural mercury $c_2=0.1318$ is not enough, and we must use the nuclei 199 too. We will do this in the next section.

For the planar model we need one more type of event. With $w=(2r,2r,-r)$, the energy of a pair can be written as $-|J_{ij}|(aP_{ij}+bQ_{ij})$ up to a constant, with $Q_{ij}$ being the operator which sends $+-$ and $-+$ to the sum $(+-)+(-+)$, and vanishes on $++$ and $--$, and with the following coefficients:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
pair&199-199&199-201&201-201\\
\hline
$a$&$1/2$&$r/4$&$5r^2/4$\\
\hline
$b$&0&$3r/4$&$3r^2/4$\\
\hline
$a+b$&$1/2$&$r$&$2r^2$\\
\hline
\end{tabular}
\end{center}

All these numbers are positive, so we have again random cycles, each of them having weight 2, and with the time being reversed when passing through an event of type $Q_{ij}$. There are no links, and the correlations in the plane are given by the probability for 2 spins to be in the same cycle, at time 0. With $\sigma_x^a$ being the 3 Pauli matrices at $x$, we have:

\begin{theorem}
For the planar model, without field, and for any places of the spins, we have
$$|<\sigma_x^3\sigma_y^3>|\,\leq\,<\sigma_x^1\sigma_y^1>\,\leq\,\frac{4P(s_x=s_y)-1}{3}$$
with on the right the Potts model with $4$ states $s_x$ at each atom, and with energies $-|J_{ij}|$, $-2r|J_{ij}|$, $-4r^2|J_{ij}|$ for the pairs $199$-$199$, $199$-$201$, $201$-$201$ having the same state. Also, with $s_x=(\varepsilon_x,\eta_x)$ being pairs of signs, in a field giving the energies $-h\sum_x\sigma_x^1$ and $-h\sum_x\varepsilon_x$, with $h\geq0$, we have $0\leq\,<\sigma_x^1>\,\leq\,<\varepsilon_x>_{\rm Potts}$.
\end{theorem}

\begin{proof}
The spin along the axis changes sign when the time is reversed, so $<\sigma_x^3\sigma_y^3>$ is the average of a sign, over the event that $x,y$ are in the same cycle, and this gives the first inequality. For the second one, we call open the bonds having at least one event. An event can join 2 cycles, or cut a cycle, or leave the number of cycles unchanged, so it multiplies the weight by at most 2. When $i,j$ are not connected by the other open bonds, the first event joins 2 cycles, and multiplies the weight by $1/2$. So with $s=(a+b)|J_{ij}|/T$, the probability for the bond $(ij)$ to be open, divided by the probability to be closed, with everything else being fixed, is at most
$$\sum_{n\geq1}\frac{s^n}{n!}\,2^{n-2}=\frac{e^{2s}-1}{4}\quad,\quad\sum_{n\geq1}\frac{s^n}{n!}\,2^n=e^{2s}-1$$
when $i,j$ are not connected by the other open bonds, respectively when they are. These are the quotients for the open bonds of the Potts model with 4 states \cite{fka}, with energies $-2(a+b)|J_{ij}|$, which are those in the statement. As before, the open bonds can be compared, and since in the Potts model the probability of connection is the number on the right, we obtain the result.

For the last assertion, let us use the basis where the matrices $\sigma_x^1$ are diagonal. The exchanges are the same in this basis, and $Q_{ij}$ becomes the operator which sends $++$ and $--$ to the sum $(++)+(--)$, and vanishes on $+-$ and $-+$. So the sign is now constant along each cycle, and the weights of the cycles are $2\cosh(bl)$, as in the proof of Theorem 6.2. When $i,j$ are not connected by the other open bonds, the first event gives at most $\alpha'$, so the quotient is at most $\alpha'(e^{2s}-1)/2$, and when they are, it is at most $e^{2s}-1$. These are the quotients for the Potts model in a field, and we conclude as there.
\end{proof}

The programs {\tt check\_inequalities.py} and {\tt check\_planar.py} test the inequalities in this section on 300 random graphs with 4 atoms for each model, by computing everything exactly, and find no exception. In the planar case we do not have a bound in the other sense, because there is no part of the system where the spins do not move.

\section{Order above the percolation threshold}

We prove here Theorem C. We consider the Ising model of mercury, with $J_1,J_2<0$, and with no other couplings. We say that there is order when the average over the places of $<\sigma_x\sigma_y>$, with $\sigma_x=0$ when there is no spin at $x$, stays bigger than a constant $\delta>0$ for any atoms $x,y$, when the size of the sample goes to infinity. Our sample is a big box, without periodic conditions.

The idea is as follows. In the picture with cycles and links, a nucleus 201 does not move. Consider a path in the crystal, having nuclei 201 at the ends, and nuclei 199 in between. If in a short interval of time we have a link, then exchanges one after another along the path, and then a link, then the 2 nuclei 201 are in the same component, no matter what happens elsewhere:

\begin{center}
\begin{tikzpicture}[scale=.95]
\fill[gray!15] (-.4,1) rectangle (5.4,2.2);
\foreach \x in {1,2,3,4} \draw[gray!60] (\x,0)--(\x,3.2);
\foreach \x in {0,5} \draw[blue,very thick] (\x,0)--(\x,3.2);
\draw[magenta,very thick] (1,1.15)--(1,1.3)--(2,1.45)--(2,1.55)--(3,1.7)--(3,1.8)--(4,1.95)--(4,2.08);
\draw[brown,very thick,dashed] (0,1.15)--(1,1.15) (4,2.08)--(5,2.08);
\foreach \p in {(0,1.15),(1,1.15),(4,2.08),(5,2.08)} \fill[brown] \p circle (.07);
\foreach \x in {0,5} \node at (\x,-.35) {\small 201};\foreach \x in {1,2,3,4} \node at (\x,-.35) {\small 199};
\draw[->] (-1.1,0)--(-1.1,3.2) node[left] {\small time};
\end{tikzpicture}

{\small Two nuclei 201 connected through 4 nuclei 199, in a short interval of time (gray).}
\end{center}

At low temperature the total time $1/T$ is long, so for paths of bounded length this will happen many times. The problem is that when the nuclei 201 are rare, there are places where all the paths are long. We must show that these places do not matter:

\begin{proposition}
Let $X$ be the set of occupied atoms, of density $p$, assume $c_2>0$, and let $0<s<1$. There are a number $D$ and a random set $Y$ of atoms, which contains each atom with probability $s$, independently, and independently of $X$, such that each atom of an infinite cluster of $X\cap Y$ is connected to a nucleus $201$ by a path in $X$ of length at most $D$.
\end{proposition}

\begin{proof}
Each atom of $X$ is a nucleus 201 with probability $q=c_2/p$. Let us write $1-q=(1-q_0)^8$ and $s=s_0^8$. We can choose the nuclei 201 as the union of 8 independent sets of marks, of density $q_0$ in $X$, and we will construct $Y$ as the intersection of 8 independent sets, of density $s_0$, one for each set of marks. Let $n$ be such that $(1-q_0)^n\leq1-s_0$. We use the coordinates $(i,j,k)$, and we cut the crystal into cubes of side $4n$, in 8 ways, by translating the cubes by $0$ or $2n$ in each of the 3 directions. By depth of an atom in its cube we mean the smallest distance to a face, starting with 0, and measured with the coordinates. Each atom has depth at least $n$ for one of the 8 ways of cutting.

Let us fix $X$, one of the 8 ways of cutting, with the corresponding set of marks, a cube, and a connected component $C$ of the occupied atoms in this cube. Among the depths $0,1,\ldots,n-1$ there is one such that the set $S\subset C$ of atoms having this depth has at most $|C|/n$ elements. Then
$$P({\rm no\ mark\ in\ }C)=(1-q_0)^{|C|}\leq(1-s_0)^{|C|/n}\leq(1-s_0)^{|S|}$$
and on the right we have the probability that a random set of density $s_0$ does not meet $S$. So we can construct the random set together with the marks, in such a way that when there is no mark in $C$, the random set does not meet $S$, without changing the law of the marks, or that of the random set. We do this independently for all the cubes and components, and we complete with independent choices at the empty places. Since the law of the random set does not depend on $X$, this set is independent of $X$.

Consider now an atom $x$ in an infinite cluster of $X\cap Y$, and choose the cutting where its depth is at least $n$. There is a path in $X\cap Y$ from $x$ to the exterior of the cube. The depth changes by at most 1 at each step, because the 12 vectors have coordinates $0,\pm1$, so the path meets $S$, with $C$ being the component of $x$. Thus the random set meets $S$, so there is a mark in $C$, and $x$ is connected to it by a path in $C$, of length at most $D=(4n)^3$.
\end{proof}

We can use a part of the nuclei 201 only. For instance we can keep aside a set $Z$ of nuclei 201, containing each atom of $X$ with probability $q/2$, independently, and use in the above proof the other ones, with $1-q=(1-q/2)(1-q_0)^8$. Then $Z$ is independent of $X\cap Y$, in the sense that each atom of $X\cap Y$ belongs to $Z$ with probability $q/2$, independently. We will need this in what follows.

Let us look now at the short paths, with $D$ being fixed. We call a path simple when it does not pass 2 times through the same atom, and we say that it is good when its ends are nuclei 201, and the atoms between them are nuclei 199:

\begin{proposition}
For the simple paths $P$ of length at most $2D+1$ in the crystal there are independent random variables $B_P\in\{0,1\}$, independent of the places of the $2$ kinds of nuclei too, which can be constructed together with the exchanges and links, such that
\begin{enumerate}
\item If $B_P=1$ and $P$ is good, its ends are in the same component.

\item $P(B_P=1)\geq1-\varepsilon$, with $\varepsilon\to0$ when $T\to0$.
\end{enumerate}
Here $\varepsilon$ does not depend on the size of the sample, or on the field $h\geq0$.
\end{proposition}

\begin{proof}
We cut the time $1/T$ into intervals of length 1. Let us color the paths by a finite number $K$ of colors, such that 2 paths of the same color have no neighboring or common atoms. This is possible, because each path is close to a bounded number of other paths. We associate to the paths of color $k$ the intervals number $k,k+K,k+2K,\ldots$, so that the regions of space and time associated to different paths, or to the same path and different intervals, are disjoint. By region we mean here the bonds touching the path, during the interval.

Consider a good path $P$, with $m$ bonds, and one of its intervals. We are interested in the event that in this region there is precisely one link or exchange on each bond of $P$, in the order given by the path, and nothing else. When this happens, by following the time we go from the first nucleus 201 to the last one, as in the above picture, so these are in the same component. Let us fix everything outside the region. Adding an exchange or a link multiplies the weight by a number between $1/2$ and $2$, as explained in the proof of Theorem 6.2, for any $h\geq0$. So, with $a_0$ being the smallest intensity, and $l$ being the sum of the intensities in the region, the probability of our event is at least
$$\frac{e^{-l}(a_0/2)^m/m!}{e^{-l}\sum_k(2l)^k/k!}=\frac{(a_0/2)^me^{-2l}}{m!}$$
because the times in an interval of length 1 are in the good order with probability $1/m!$. This is bigger than a number $\delta>0$, which depends only on $D$ and on the couplings.

Since this holds for any configuration outside the region, by looking at the regions one by one we can find independent variables with $P=\delta$, such that when such a variable is 1, and the path is good, the event happens. We define $B_P$ to be 1 when this happens for at least one of the intervals of $P$. There are at least $1/KT-2$ of them, so $\varepsilon\leq(1-\delta)^{1/KT-2}$, and this goes to 0 when $T\to0$.
\end{proof}

We can prove now our main result, by putting together the above 2 propositions:

\begin{theorem}
For the Ising model of mercury, with $J_1,J_2<0$, with $c_2>0$, and with $c_1+c_2>p_c$, there is order at low temperature.
\end{theorem}

\begin{proof}
Let $s,t<1$ be such that $pst>p_c$, and choose $Y,D$ as in Proposition 7.1, with the set $Z$ being kept aside. For an atom $x$ let $U_x=1$ when $B_P=1$ for all the simple paths $P$ of length at most $2D+1$, contained in the ball of radius $D+1$ around $x$. The variables $U_x,U_y$ are independent when $x,y$ are far enough, and $P(U_x=1)\to1$ when $T\to0$. By a theorem of Liggett, Schonmann and Stacey \cite{lss}, for $T$ small the atoms with $U_x=1$ contain a set $U$ having each atom with probability $t$, independently, and independent of $X,Y,Z$. Thus $W=X\cap Y\cap U$ has density $pst>p_c$, and has an infinite cluster, which is unique. Let $\theta>0$ be the probability for an atom to belong to it.

Each atom $x$ of this cluster is connected to a nucleus 201, denoted $x'$, by a path in $X$ of length at most $D$, and when $x$ itself is a nucleus 201 we take $x'=x$. If $x,y$ are neighbors in the cluster, by going from $x'$ to $x$, then to $y$ and to $y'$, and by removing the loops, we obtain a simple path in $X$, of length at most $2D+1$, in the ball around $x$. The nuclei 201 cut this path into good paths, and since $x\in U$, we conclude that $x',y'$ are in the same component. So all the nuclei $x'$ are in the same component, and in particular those of the cluster which are of type 201.

Now if $x,y$ belong both to the cluster, which happens with probability at least $\theta^2$, and both to $Z$, which happens then with probability $(q/2)^2$, we obtain $x\sim y$. In a finite box we must require in addition that $x,y$ are connected by $W$ inside the box, far from the boundary, and the probability of this converges to the previous one. Since the correlations are positive for any places, the average of $<\sigma_x\sigma_y>$ is at least $(q\theta/2)^2$, up to an arbitrarily small error.
\end{proof}

The same proof gives the magnetization. If $x\in Z$ is in the infinite cluster, the number of nuclei 201 in its component goes to infinity with the size of the sample, because along a path in the cluster the nuclei corresponding to atoms at distances $0,2D+1,4D+2,\ldots$ from $x$ are different. In a field $h>0$ the average of $\sigma_x$ is $\tanh(hl/T)$, with $l$ being the length of the component, and this goes to 1. So the average magnetization is at least $q\theta/2$, for any $h>0$, and this remains true when $h\to0$ after the size goes to infinity.

At the threshold there is no order. Here we do not need to know if there is an infinite cluster at $p=p_c$, because the temperature helps:

\begin{theorem}
For both models of mercury, with $J_1,J_2<0$, there is no order at any $T>0$ when $c_1+c_2\leq p_c$.
\end{theorem}

\begin{proof}
By Theorem 6.2 and Theorem 6.4, and their proofs, the correlation of $x,y$ is at most the probability for $x,y$ to be connected by open bonds, and these are contained in independent bonds, open with probability $u<1$, for a certain number $u$ depending on $T$. We can realize such a bond by choosing independently 2 half bonds, each with probability $\sqrt{u}$, and by saying that the bond is open when both half bonds are open. If an atom is connected to other ones, then at least one of its 12 half bonds is open. This happens with probability $v=1-(1-\sqrt{u})^{12}<1$, independently for all the atoms. So the clusters are contained in those of the occupied atoms having this property, whose density is $(c_1+c_2)v<p_c$. These clusters are finite, and so the probability for $x,y$ to be connected goes to 0 with the distance. By the same theorems, in a field $h>0$ the magnetization is at most the average of $\tanh(hm/T)$, with $m$ being the size of the cluster, and this goes to 0 when $h\to0$.
\end{proof}

Together with Theorem 1.2, this finishes the proof of Theorem C. For natural mercury we have $p=0.3005$, which is above the numerical value $0.1992$ of the threshold, so there is order at low temperature, in the Ising case, with the couplings of the 12 neighbors, when they are ferromagnetic. The proof says nothing reasonable about the ordering temperature, because the numbers $\delta$ are very small. As for the planar model, where by order we mean that of the components in the plane, there the nuclei 201 are exchanged too, and we have no fixed points. The proofs which are known for such spins, without random places, use a symmetry of the crystal with respect to reflections, which is lost here:

\begin{question}
Can one prove that there is order at low temperature for the planar model, or for the isotope $199$ alone, when the concentration is above $p_c$?
\end{question}

\section{Magnetization at low temperature}

We prove here Theorem D. We consider the Ising model of mercury, with $J_1,J_2<0$, with no other couplings, and with $c_1+c_2=1$, $0<c_2<1$. By magnetization $m(T)$ we mean the average of $<\sigma_x>$ over the atoms and over the places, in a field $h>0$, when the size of the sample goes to infinity, and then $h\to0$. Theorem 5.4 is about one reversed spin, and here we must deal with many of them. Let us subtract from the energy its minimal value, so that it becomes
$$H=\sum_eH_e+h\sum_x(1-\sigma_x)$$
with $H_e$ being $\frac{|J_e|}{2}(1-P_e)$ for the pairs 199-199, and $\frac{g|J_e|}{2}(1-E_e)$, $\frac{g^2|J_e|}{2}(1-E_e)$ for the other 2 types of pairs. The operator $D_{xy}=1-E_{xy}$ is the projection on the states where the spins at $x,y$ are different, and when this happens we say that $x,y$ disagree. The first idea is that a disagreement can be transported to a nucleus 201, by using exchanges:

\begin{proposition}
Let $x_0,x_1,\ldots,x_k$ be a simple path, with $x_k$ being a nucleus $201$. In any state we have
$$<D_{x_0x_k}>\,\leq\,Ck\sum_{i=1}^k<H_{x_{i-1}x_i}>$$
with $C$ depending only on the couplings.
\end{proposition}

\begin{proof}
Let $U$ be the product of the exchanges along $x_0,x_1,\ldots,x_{k-1}$, which brings the spin from $x_0$ to $x_{k-1}$, and does not touch $x_k$. We have then $D_{x_0x_k}=U^*DU$, with $D$ being the projection for the last bond. By replacing the exchanges with 1 one by one, for any vector $\psi$ we obtain
$$||D_{x_0x_k}\psi||=||DU\psi||\leq||D\psi||+\sum_{i=1}^{k-1}||(1-P_{x_{i-1}x_i})\psi||$$
where the exchanges are just operators, which can be used for the nuclei 201 too. Now $1-P$ is twice the projection on the antisymmetric vector, where the 2 spins disagree, so we have $||(1-P)\psi||^2\leq4<D\psi,\psi>$ for any pair, and this is $2<(1-P)\psi,\psi>$ for the pairs 199-199. Thus for all the pairs each square on the right is at most a constant times $<H_e\psi,\psi>$, and we conclude by using the inequality of Cauchy-Schwarz.
\end{proof}

The program {\tt check\_transport.py} tests this inequality between operators, for paths of up to 7 bonds. The second idea is that the disagreements determine the whole configuration, up to a global sign, and so when they are rare the entropy is small. This gives an estimate in the other sense:

\begin{proposition}
Let $d$ be the proportion of the bonds of the cubic network whose ends disagree, averaged over everything. Then for $T$ small, for any $h\geq0$, and for big samples we have
$$d\leq e^{-cT^{-3/5}}$$
with $c>0$ depending only on $c_2$ and on the couplings.
\end{proposition}

\begin{proof}
(1) Let $\varepsilon$ be the average energy $\sum_e<H_e>$, divided by the number of atoms. Consider a cube of side $L$, and assume that at least a part $\delta=c_2/2$ of its atoms are of type 201. We join each atom $x$ of the cube to each nucleus $y$ of type 201 in the cube, by changing the 3 coordinates one after another. These paths have length at most $3L$, and each bond belongs to at most $CL^4$ of them, because 2 of the 6 coordinates of $x,y$ are fixed by the bond. So by Proposition 8.1 we have, with $C$ being constants which can change from a line to another:
$$\sum_{x,y}<D_{xy}>\,\leq\,CL^5\sum_e<H_e>$$
If $x,x'$ are neighbors and disagree, then one of them disagrees with $y$. By averaging this over the nuclei $y$, whose number is at least $\delta L^3$, we obtain for each such cube
$$\sum_{(xx')}<D_{xx'}>\,\leq\,CL^2\sum_e<H_e>$$
The other cubes have probability at most $e^{-bL^3}$. We cut now the crystal into cubes of side $L$, and we average over the $L^3$ ways of doing this, so that each bond is inside a cube with probability $1-1/L$. We obtain in this way
$$d\leq CL^2\varepsilon+Ce^{-bL^3}$$
up to a term coming from the boundary, which goes to 0 when the size of the sample goes to infinity.

(2) The minimal energy is 0, so the partition function is at least 1, and the entropy is at least the average energy divided by $T$. On the other hand, the entropy can only increase when we measure all the spins along the axis, and the result of the measurement is determined by one spin, and by the disagreements of the bonds of the cubic network, 3 for each atom. With $f(x)=-x\ln x-(1-x)\ln(1-x)$, which is concave, and at most $x\ln(e/x)$, we obtain
$$\frac{\varepsilon}{T}\leq3f(d)\leq3d\ln(e/d)$$
again up to a term going to 0 with the size. So either we have $d\leq2Ce^{-bL^3}$, or we have $d\leq2CL^2\varepsilon\leq6CL^2Td\ln(e/d)$, which gives $d\leq e^{1-1/(6CL^2T)}$. By choosing $L$ of order $T^{-1/5}$, both $L^3$ and $1/L^2T$ are of order $T^{-3/5}$, and we obtain the result.
\end{proof}

When the disagreements are rare the spins are almost all equal, but they could be almost all down. This is where we need the results in the previous section, and we obtain:

\begin{theorem}
For the Ising model of mercury, with $J_1,J_2<0$, $c_1+c_2=1$ and $0<c_2<1$, we have
$$e^{-CT^{-3/5}}\leq1-m(T)\leq e^{-cT^{-3/5}}$$
for $T$ small, with $C>c>0$ depending only on $c_2$ and on the couplings.
\end{theorem}

\begin{proof}
(1) For the upper bound, we cut the crystal into cubes of a fixed side $b$, and in each cube we choose a nucleus 201, if there is one. The chosen nuclei in 2 neighboring cubes are joined by a path of length at most $4b$, inside these cubes, and the nuclei 201 cut this path into good paths. We associate each path to the cube containing its first end, in the order of the coordinates, and we call a cube good when it contains a nucleus 201, and when $B_P=1$ for all its simple paths of length at most $4b$, with $B_P$ as in Proposition 7.2. The cubes are good independently, with a probability which is as close to 1 as we want, for $b$ big, and then for $T$ small, and the nuclei chosen in 2 neighboring good cubes are in the same component.

Consider an atom $x$, and the $R$ cubes which are above it, one after another in the third direction. The horizontal layers of cubes containing them are independent, and in each layer our cube is connected by good cubes to a distance of $n$ cubes, with probability at least $\eta>0$, by percolation in the plane. If this happens for one of the layers, let $y$ be the chosen nucleus in the first such cube. Its component contains at least $n$ nuclei 201, so $\sigma_y=-1$ has probability at most $e^{-2hn/T}$. And if $x,y$ disagree, then some bond in a box of side $CR$ has ends which disagree. Thus the average proportion $u$ of spins which are down satisfies
$$u\leq(1-\eta)^R+e^{-2hn/T}+CR^3d$$
when the size of the sample goes to infinity. With $n\to\infty$, then $h\to0$, and with $R$ of order $T^{-3/5}$, the result follows from Proposition 8.2, because we have $1-m(T)=2u$.

(2) For the lower bound, we consider disjoint cubes of side $L$, separated by one layer of atoms. In each cube having only nuclei 199, we choose either the state with all the spins up, or one reversed spin, in the state given by a product of sines vanishing at the boundary, as in the proof of Theorem 5.4. All the other spins are up. By taking products we obtain orthogonal states, and their energies are at most $C/L^2+2h$ for each cube with a reversed spin, because the cubes are not neighbors. By the inequality of Jensen, applied to each of these states, the partition function $Z$, for a sample having $V$ atoms, satisfies
$$\frac{1}{V}\,\mathbb E(\ln Z)\geq\frac{c_1^{L^3}}{(L+1)^3}\,\ln\left(1+e^{-(C/L^2+2h)/T}\right)$$
up to a term going to 0 with the size. On the other hand $\ln Z$ is at most the entropy, which is at most the sum of the entropies of the spins, so the number on the left is at most $f(u)$. By letting $h\to0$, and with $L$ of order $T^{-1/5}$, we obtain $f(u)\geq e^{-CT^{-3/5}}$. But $f(u)\leq2\sqrt{u}$, and this gives the result.
\end{proof}

This answers the question about the magnons, and shows that a small quantity of nuclei 201 changes the law of Bloch completely. When there are empty places, the situation should be different. Indeed, a line of $L$ nuclei 199, attached to the rest by one of its ends only, has a probability of order $e^{-CL}$, instead of $e^{-CL^3}$, and a reversed spin has there the same energy, of order $1/L^2$. By taking $L$ of order $T^{-1/3}$, we are led to:

\begin{question}
For $c_1,c_2>0$ and $p_c<c_1+c_2<1$, is it true that the magnetization $m(T)$ differs from its limit at $T=0$ by a quantity of order $\exp(-CT^{-1/3})$?
\end{question}

\section{Ordering temperatures from permutations}

In order to find the ordering temperatures, we simulate the random exchanges and links, on a computer, with the time being continuous, so without any discretization. This is an algorithm of loop type, see \cite{eve}. The program {\tt mixture.c} does this, by alternating as in \cite{lcd} the choice of the events, at given spins, and the choice of the spins, which are constant on each component.

For the planar model we use in the same way the events of type $P_{ij}$ and $Q_{ij}$ from section 6. In this case the total spin in the plane does not commute with the energy, and what we compute is the square of the magnetization, averaged over the 2 times.

As a check, the program {\tt check\_mixture.py} makes exact computations, on samples of 8 atoms, averaged over the $2^8$ choices of the isotopes. For instance for $c_1=c_2=0.5$, $J_2=0.7J_1$ and $T=0.8|J_1|$, the energy per spin is $-1.3997$ and $-1.0365$ for the 2 models, in units of $|J_1|$, while the program finds $-1.4004$ and $-1.0339$. Also, for $c_1=1$ and $J_1=J_2=-J$ the network is the one of silver, where the ordering temperature is known to be $2.0J$ \cite{gbp}, and we find this value.

The ordering temperature is the one where the square of the magnetization, multiplied by $L^{1.036}$, does not depend on the size $L$. This exponent is almost the same for the ferromagnets of Ising, planar and usual type. The program {\tt crossing.py} finds the point where the curves for 2 sizes cross, by using 5 temperatures. Here are the results for natural mercury, with $J_1=J_2=-J$, as computed by {\tt sizes.py}, for several pairs of sizes, with 60 to 200 random samples for the smaller size, 16 to 60 for the bigger one, and 300 or 400 steps for each sample:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
sizes&6, 12&10, 20&20, 40\\
\hline
$T_c/J$, Ising model&$0.507\pm0.008$&$0.481\pm0.010$&$0.478\pm0.003$\\
\hline
$T_c/J$, planar model&$0.198\pm0.004$&$0.181\pm0.005$&$0.187\pm0.002$\\
\hline
\end{tabular}
\end{center}

The errors are only the statistical ones, with the exponent being fixed, and the changes with the size are bigger. We conclude that $T_c$ is about $0.48J$ and $0.19J$, with the second number being less certain. The 2 models have thus very different temperatures, although their numbers $\kappa_2$ are almost the same. When changing the quotient $J_2/J_1$, with $J=(|J_1|+|J_2|)/2$, we obtain, with sizes 10 and 20:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$J_2/J_1$&0.8&1&1.4\\
\hline
$T_c/J$, Ising model&$0.487\pm0.010$&$0.481\pm0.010$&$0.481\pm0.012$\\
\hline
$T_c/J$, planar model&$0.188\pm0.005$&$0.181\pm0.005$&$0.180\pm0.004$\\
\hline
\end{tabular}
\end{center}

Thus $T_c$ depends practically only on the average $J$ of the 2 couplings, which is a good thing, because this average is what we know best. For the full crystal of nuclei 199 we find $2.01J$, with sizes 8 and 16, in agreement with \cite{gbp}.

We can also change the proportion of the 2 isotopes, by keeping the same number of spins, $c_1+c_2=0.3005$. The program {\tt isotopes.py} gives the following picture:

\begin{center}
\begin{tikzpicture}[xscale=6.5,yscale=6]
\draw[->] (0,0)--(1.12,0) node[right] {\small part of 201};\draw[->] (0,0)--(0,.68) node[right] {$T_c/J$};
\foreach \x in {.2,.4,.6,.8,1} \draw (\x,.01)--(\x,-.01) node[below] {\small $\x$};
\foreach \y in {.2,.4,.6} \draw (.01,\y)--(-.01,\y) node[left] {\small $\y$};
\draw[gray,thick,densely dotted] (.4386,0)--(.4386,.62) node[above] {\small natural};
\draw[magenta,very thick] plot[smooth] coordinates {(0,.166) (.2,.389) (.4386,.481) (.7,.546) (1,.584)};
\foreach \p in {(0,.166),(.2,.389),(.4386,.481),(.7,.546),(1,.584)} \fill[magenta] \p ellipse (.012 and .013);
\draw[blue,very thick] plot[smooth] coordinates {(0,.166) (.4386,.181) (.7,.170) (1,.147)};
\foreach \p in {(0,.166),(.4386,.181),(.7,.170),(1,.147)} \fill[blue] \p ellipse (.012 and .013);
\node[magenta] at (.85,.505) {\small Ising};\node[blue] at (.85,.115) {\small planar};
\end{tikzpicture}

{\small The ordering temperature, when changing the proportion of the 2 isotopes.}
\end{center}

In the Ising case, by replacing only 20\% of the spins 199 by nuclei 201 the ordering temperature is multiplied by more than 2. This is because the usual spins fluctuate a lot close to the percolation threshold, and the nuclei 201 block these fluctuations. In the planar case the isotopes play a much smaller role, with the temperature going down from $0.18J$ to $0.15J$ when only the nuclei 201 are left.

We can compare now with the upper bounds. We already have the mixed Potts model, simulated by {\tt mixpotts.c}. There is also an explicit bound, as follows:

\begin{theorem}
For the Ising model of mercury, with $J_1,J_2<0$ only, there is no order when $\gamma\rho<1$, with $\gamma=(Z/12)^{1/21}\simeq10.26$, where $Z$ is the number of simple paths of length $22$ starting from an atom, and with $\rho$ being the biggest eigenvalue of the matrix
$$\begin{pmatrix}c_1\tanh(j/2T)&c_2\tanh(gj/4T)\\c_1\tanh(gj/4T)&c_2\tanh(g^2j/4T)\end{pmatrix}$$
where $j=\max(|J_1|,|J_2|)$. For natural mercury, with $J_1=J_2$, this gives $T_c\leq1.07J$.
\end{theorem}

\begin{proof}
According to Theorem 6.2, the correlations are at most the probabilities of connection for the mixed Potts model. By using $v_{ij}/4\leq v_{ij}/2$ for the pairs 199-199, its open bonds are contained in those of the usual random cluster model with 2 states, having the same numbers $v_{ij}$. This describes an Ising model, with couplings $K_{ij}$ given by $e^{2K_{ij}}-1=v_{ij}$, so $K_{ij}$ is $|J_{ij}|/2T$, $g|J_{ij}|/4T$ and $g^2|J_{ij}|/4T$ for the 3 types of pairs. By \cite{fis} the correlation of $x,y$ is at most the sum over the simple paths from $x$ to $y$ of the products of the numbers $\tanh K_{ij}$. When averaging over the places, each new atom of the path gives a factor $c_1$ or $c_2$. As for the places, let us cut the path into pieces of length 21. By symmetry, when the last bond is fixed there are at most $Z/12$ choices for the next piece, because together they form a simple path of length 22. So the sum over $y$ of the correlations is at most a constant times a sum of powers of $\gamma\rho$, which is finite for $\gamma\rho<1$. The number $Z=20458835772261851432748$ was computed in \cite{sbb}, and the last assertion is a computation, done by {\tt bound.py}.
\end{proof}

Here is a summary, for the Ising model of natural mercury, with $J_1=J_2$, and with the temperatures being divided by $J$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&paths&mean field&mixed Potts&mercury\\
\hline
$T_c/J$&1.07&0.99&0.60&0.48\\
\hline
\end{tabular}
\end{center}

The first number is an upper bound, and so is the ordering temperature of the mixed Potts model, but the value given here comes from a simulation, with sizes 10 and 20. We can see that this model is quite close to the truth, only 25\% above. For cadmium the similar bound was more than 6 times bigger than the true value \cite{lcd}, so the comparison is much better when there are Ising spins around. In the planar case the same proof, with the Potts model from Theorem 6.4, gives $T_c\leq1.19J$, and the ordering temperature of this Potts model is about $0.60J$, as computed by {\tt potts\_tc.py}. Here the truth is 3 times smaller.

With $J$ between 6 and 12 kHz, as found in section 4, we obtain the following ordering temperatures, in microkelvins, with the values for $J=8$ kHz in the first line:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&Ising&planar&isotope 199 only, $c_1=1$\\
\hline
$J=8$ kHz&0.18&0.07&0.8\\
\hline
$J$ between 6 and 12 kHz&0.14--0.28&0.05--0.11&0.6--1.2\\
\hline
\end{tabular}
\end{center}

For natural cadmium the same method gives $0.0016$ $\mu$K, so natural mercury is much better, by a factor between 30 and 200. We should not forget however that all this is with the couplings of the 12 neighbors only. The other ones are the subject of the next section.

\section{The far couplings}

We add now all the other couplings from section 4, with the damping $\mu=18$ \AA. For $\lambda=1.038$ the sum of the couplings of an atom is $-11.3J$, instead of $-12J$ for the 12 neighbors only, so for the uniform order the far couplings almost compensate each other. For $\lambda=1$ this sum is only $-7.8J$, but for the helix in Theorem 4.1 we have $-11.4J$. In order to see what happens for the mixture, let us start with the mean field theory, where each spin sees only the averages of the other ones:

\begin{proposition}
In the mean field theory, the first order which appears when cooling is a wave, whose momentum is the one which minimizes $\widehat{J}$, with the spins in the direction $a$ where $x_a$ is the biggest, at the temperature
$$T=\frac{x_a}{4}\max_k\big(-\widehat{J}(k)\big)$$
Thus the spins are parallel to the axis in the Ising model, and orthogonal to it in the planar model.
\end{proposition}

\begin{proof}
Let $m_x$ be the average of $w_aS_x^a$, over the 2 isotopes and the empty places too, with their concentrations. A spin $1/2$ in a small field has average equal to the field divided by $4T$, so for small averages, by using the definition of $x_a$, we have $m_x=-\frac{x_a}{4T}\sum_RJ_Rm_{x+R}$. A wave with momentum $k$ is a solution when $4T=-x_a\widehat{J}(k)$, and the first order is the one with the biggest $T$. As for the numbers $x_a$, these are those in section 5, the biggest one being $x_3=0.330$ for the Ising model, and $x_1=x_2=0.240$ for the planar one.
\end{proof}

So for the planar model we can have a helix, with the spins turning in the planes orthogonal to the axis. In the Ising model we have instead a wave with the spins parallel to the axis, whose size and sign change from a plane to another. For $\lambda$ between 1 and 1.06 the above formula gives temperatures between $0.87J$ and $1.06J$ in the Ising case, close to the $0.99J$ for the 12 neighbors, as computed by {\tt meanfield.py}.

The mean field theory forgets however the random places, and for knowing if the order survives them we need simulations. With couplings of different signs, the permutations and links from section 6 have weights of both signs, so they cannot be used. The way out is to replace the nuclei 199 by classical vectors, of length $\sqrt{3}/2$, which is the good value for the square of a spin $1/2$. In the Ising model the nuclei 201 do not need any change, because they are classical anyway. In the planar model they are replaced by vectors too, with the components multiplied by $(2r,2r,-r)$.

The program {\tt far.c} does this, in boxes of size $L^3$, with periodic conditions, and with each coupling being summed over the periods. It uses between 12 and 23 temperatures, with exchanges between them. We compared it with a slow and independent program, in {\tt check\_far.py}. For the bigger sizes we made 2 series of simulations, for the same places of the spins, starting with the ordered state, and with a random one. This is an important test here, because the walls between domains disappear very slowly. The results agree for $L=14$ and $L=16$, but not for $L=18$ and $L=21$, where the simulations are too short, as we will see. With $n_x$ being the number of the plane containing $x$, and with $N$ being the number of spins, we look at
$$S(\theta)=\Big<\Big|\frac{1}{N}\sum_xs_xe^{in_x\theta}\Big|^2\Big>$$
where $s_x$ is the component of the moment in the direction of the axis, for the Ising model. For the planar model we add the numbers obtained for the 2 components orthogonal to the axis. Here is what we find in the Ising model, at $T=0.48J$, for 2 values of $\lambda$:

\begin{center}
\begin{tikzpicture}[xscale=.052,yscale=1]
\draw[->] (0,0)--(192,0) node[right] {$\theta$};\draw[->] (0,0)--(0,4) node[right] {$S$};
\foreach \x in {60,120,180} \draw (\x,.06)--(\x,-.06) node[below] {\small $\x^\circ$};
\foreach \y/\l in {1/.05,2/.1,3/.15} \draw (.9,\y)--(-.9,\y) node[left] {\small $\l$};
\foreach \x/\y in {0.00/2.905,22.50/0.024,45.00/0.017,67.50/0.012,90.00/0.010,112.50/0.007,135.00/0.004,157.50/0.004,180.00/0.003} {\draw[magenta,very thick] (\x,0)--(\x,\y);\fill[magenta] (\x,\y) ellipse (1.1 and .06);}
\foreach \x/\y in {0.00/0.013,25.71/0.044,51.43/0.886,77.14/0.077,102.86/0.015,128.57/0.007,154.29/0.006,180.00/0.005} {\draw[blue,very thick] (\x,0)--(\x,\y);\fill[blue] (\x,\y) ellipse (1.1 and .06);}
\node[magenta,right] at (3,3.3) {\small $\lambda=1.038$};\node[blue,right] at (54,1) {\small $\lambda=1$};
\end{tikzpicture}

{\small The numbers $S(\theta)$ for the Ising model, with $\lambda=1.038$, $L=16$ (magenta), and $\lambda=1$, $L=14$ (blue).}
\end{center}

So for $\lambda=1.038$ we have the uniform order, as for the 12 neighbors. For $\lambda=1$ there is a sharp peak at $\theta=51.4^\circ$, which is the angle allowed by the box which is closest to the $51.9^\circ$ of the helix in section 4, and nothing special elsewhere. The period is of 7 planes, meaning 15.7 \AA. Here are the averages of $s_x$ in the consecutive planes, for one configuration, with $L=21$ and $T=0.1J$, and we can see the domains:

\begin{center}
\begin{tikzpicture}[xscale=.5,yscale=1.7]
\draw[->] (-.4,0)--(21.2,0) node[right] {\small axis};\draw[->] (-.4,-.8)--(-.4,.95) node[right] {\small moment};
\foreach \y in {-.5,.5} \draw (-.3,\y)--(-.5,\y) node[left] {\small $\y$};
\foreach \x/\y in {0/0.625,1/0.435,6/0.476,7/0.563,8/0.241,13/0.342,14/0.573,15/0.394,20/0.503} \draw[magenta,line width=5pt] (\x,0)--(\x,\y);
\foreach \x/\y in {2/-0.316,3/-0.586,4/-0.507,5/-0.034,9/-0.364,10/-0.632,11/-0.365,12/-0.060,16/-0.134,17/-0.548,18/-0.640,19/-0.243} \draw[blue,line width=5pt] (\x,0)--(\x,\y);
\end{tikzpicture}

{\small The average moment in 21 consecutive planes, for the Ising model with $\lambda=1$. The biggest possible value is 0.73.}
\end{center}

For finding the ordering temperatures we compare, as in the previous section, the numbers $L^{1.036}S(\theta)$ for 2 sizes, with $\theta$ being the angle of the order. The program {\tt far\_tc.py} gives the following results, for sizes 8 and 16 for the uniform order, 7 and 14 for $\lambda=1$, and 9 and 18 for $\lambda=1.015$. We have between 12 and 600 samples, and the errors are found by choosing again the samples at random, among those that we have. For the domains this is only the temperature where they appear, as explained below:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$T_c/J$&12 neighbors&$\lambda=1.06$&$\lambda=1.038$&$\lambda=1$\\
\hline
Ising model&$0.590\pm0.007$&$0.823\pm0.009$&$0.616\pm0.007$&$0.50\pm0.01$, domains\\
\hline
planar model&$0.340\pm0.006$&--&$0.378\pm0.006$&$0.315\pm0.007$, helix\\
\hline
\end{tabular}
\end{center}

For the 12 neighbors we can compare with the true values, found in the previous section, which are $0.48J$ and $0.19J$. So by using classical spins we overestimate the temperature by about 25\% in the Ising model, and by about 80\% in the planar one. With this in mind, for $\lambda=1.038$, the value for cadmium, the far couplings change the ordering temperature of the Ising model by 4\% only. If the same holds for the true spins, the conclusions in the previous section remain valid. For $\lambda=1.06$ the temperature is higher, by 40\%. But when approaching the limit $\lambda\simeq1.028$ things are different. For $\lambda=1.015$ the full crystal has a helix with angle $40^\circ$, and here we see no crossing, down to $0.30J$. At this temperature, when passing from $L=9$ to $L=18$ the peak is divided by a number between 2.5 and 3.7, according to the start. So if there is an order here, it must be at lower temperatures.

What about the domains, for $\lambda=1$? With a true order, the number $S(\theta)$ at the peak would converge to a nonzero limit, when $L$ is big. We have the following values, with the last 2 columns being for the ordered start, and for the random one:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$L$&7&14&21, ordered&21, random\\
\hline
Ising model, $T=0.38J$&$0.108\pm0.001$&$0.062\pm0.002$&$0.044\pm0.002$&$0.034\pm0.003$\\
\hline
planar model, $T=0.18J$&$0.158\pm0.001$&$0.125\pm0.003$&$0.120\pm0.003$&$0.111\pm0.004$\\
\hline
\end{tabular}
\end{center}

For $L=21$ the 2 starts give different results, so the simulations are too short, and these numbers only show where the true value should be. In the Ising model the peak decreases a lot, by 42\% from $L=7$ to $L=14$, and then by 29\% to 45\%. This can be a decrease to 0, like a power of $L$, but with 3 sizes we cannot exclude a limit which is small, and nonzero. In the planar model the decrease is slower, by 21\%, and then by 4\% to 11\%, which is what one expects for a helix which survives the random places.

There is a simple reason for a difference between the 2 models. In the planar model, moving the helix along the axis is the same as turning all the spins around the axis, and this does not change the energy, for any places of the spins. In the Ising model the energy changes, and we can say by how much:

\begin{proposition}
In a box with $L$ multiple of $7$, with periodic conditions, consider the classical states of the Ising model where the spins in each plane are parallel to the axis, all up or all down, with a period of $7$ planes. When moving such a state by one plane, the energy changes by a random quantity, whose average is $0$, and whose variance is
$$v^2\sum_{x<y}b_{xy}^2+m^2v\sum_x\Big(\sum_{y\neq x}b_{xy}\Big)^2$$
with $m,v$ being the average and the variance of the size of the moment of an atom, and with $b_{xy}=J_{xy}(a_xa_y-a_x'a_y')$, where $a_x,a_x'=\pm1$ are the signs before and after. This is of order $L^3$, when $J_1\neq0$, and when the $7$ signs are not all equal.
\end{proposition}

\begin{proof}
The sizes $W_x$ of the moments are independent, with values $0,\sqrt{3}/2,3r/2$, and the energy changes by $\sum_{x<y}b_{xy}W_xW_y$, up to a sign. The average vanishes because the 2 states differ by a translation. By writing $W_x=m+V_x$, we are left with $m\sum_xV_x\sum_yb_{xy}$ and with $\sum_{x<y}b_{xy}V_xV_y$, whose terms are all orthogonal, and this gives the formula. This is at most of order $L^3$, because the couplings are summable. In the other sense, if $b_{xy}=0$ for all the close neighbors, then the product of the signs of 2 consecutive planes would be the same everywhere. So the signs would be all equal, or would alternate, and this is not possible with period 7.
\end{proof}

For the domains having 4 planes up and 3 planes down, with $\lambda=1$, the program {\tt check\_pinning.py} finds that the typical change is $0.51JL^{3/2}$, with the formula being in agreement with a direct test on 4000 samples. So the random places have preferred positions for the domains, and they pin them. According to Imry and Ma \cite{ima}, in 3 dimensions such an effect destroys the order at big distances, when the wave can move continuously, and what can remain is a slow decrease of the correlations, as in the theory of pinned waves \cite{nat}. But a wave can also be held by the crystal, when its period is a whole number of planes, and then the order can survive a weak disorder \cite{ena}. The uniform order does not have this problem, because the random places do not prefer up, or down.

In practice, we have quite regular domains at the scale of our boxes, which is of 21 planes, or 47 \AA. What happens at bigger distances remains open:

\begin{question}
In the Ising model with all the couplings, when the full crystal has a helix, does the peak of $S(\theta)$ survive at low temperature, when $L\to\infty$? If not, do the correlations along the axis decrease like a power of the distance, or exponentially?
\end{question}

\section{Superconductivity and possible experiments}

Mercury is a superconductor below $4.15$ K, with a critical field of 413 gauss at low temperature \cite{rei}. In this field the energy of a nucleus 199 is $7.6$ $\mu$K, much bigger than the ordering temperatures found above. So as for cadmium the order without magnetic field must appear inside the superconductor.

There a uniform order is penalized, because the electrons are paired, with opposite spins, and they cannot be aligned by the nuclei \cite{ans}. But for mercury there is something special. If this was the whole story, the Knight shift would vanish in the superconductor, and Reif found that this is not the case, with the shift being $1.6\pm0.1\%$, meaning 65\% of the normal value \cite{rei}. The accepted explanation is that in heavy metals the spins of the electrons are mixed with their motion \cite{and}. So only a part $s=0.35$ of the response to a uniform order would be lost. The situation is however not clear, because another experiment, in a bigger field, gave less than $0.5\%$ for the Knight shift \cite{kah}, corresponding to $s\geq0.8$, and also because these experiments were done on particles of a few hundred \AA, and not on big crystals.

Is the uniform order possible then? For the full crystal of nuclei 199 we can compare the energies, under some assumptions. The computation is the one in \cite{lcd}, with one more parameter, and with the theory of helices in such superconductors going back to \cite{ans}, \cite{kbb}:

\begin{theorem}
Assume that $A=-\frac{d^2}{8}\sum_{n\geq1}n^2j_n$ is positive, with $d=2.24$ \AA\ being the distance between planes, and that in the superconductor the lost energy at momentum $q$ is $s$ times the one computed in \cite{lcd}, with $0<s\leq1$. The energy per nucleus of a helix with momentum $q$ along the axis, compared to the uniform order in the normal metal, is then
$$E(q)\simeq Aq^2+\frac{\pi se}{2\xi q}$$
for $1/\xi\ll q\ll1/d$, with $e$ being the energy per nucleus of the electrons aligned by the uniform order, and $\xi$ the coherence length. The minimum of this quantity is $3Aq^2$, attained at $q=(\pi se/4A\xi)^{1/3}$, and if this $q$ is in the above range, the helix is better than the uniform order when $se>3Aq^2$.
\end{theorem}

\begin{proof}
For spins of length $1/2$ the energy of the helix in the normal metal is $\frac{1}{4}\sum_{n\geq1}j_n\cos(nqd)$, plus a constant, and by expanding at order 2 this gives $A$. The second term is the one in \cite{lcd}, multiplied by $s$. The derivative of $E$ vanishes when $\pi se/(2\xi q)=2Aq^2$, which gives the minimum. As for the uniform order, this loses $se$.
\end{proof}

Here are the numbers, computed by {\tt experiment.py}, for the couplings of free electrons, $\nu=1$. We have $e=0.63$ $\mu$K, and for $\lambda=1.038$ we have $A=2.0$ $\mu$K\,\AA$^2$. The coherence length for free electrons would be 5200 \AA, and for the true ones it must be smaller, so we take 2 values:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$s$&$\xi$ (\AA)&period (\AA)&loss, helix ($\mu$K)&loss, uniform ($\mu$K)\\
\hline
1&5000&170&0.008&0.63\\
\hline
1&2000&130&0.015&0.63\\
\hline
0.35&5000&240&0.004&0.22\\
\hline
0.35&2000&180&0.007&0.22\\
\hline
\end{tabular}
\end{center}

So even with $s=0.35$ the uniform order loses 30 or 50 times more than the helix. The period depends only on the quotient $A/e$, so it does not change when multiplying all the couplings by the same number $\nu$. It does depend on $\lambda$, and for $\lambda<1.028$ we have already a helix in the normal metal, with a much shorter period, for instance of 7 planes, meaning 16 \AA, for $\lambda=1$. We should mention that the formula for the lost energy is for a clean metal, while if the length $\mu=18$ \AA\ came from impurities, we would not be in this case. Also, a Knight shift measured in small particles does not say what happens at the momentum of the helix. So these numbers show what can be expected, and are not a proof.

For natural mercury the conclusions depend on the model. In the planar model all the spins can be in the planes orthogonal to the axis, and the helix turns them inside these planes, so it is not disturbed by the nuclei 201. In the Ising model the nuclei 201 cannot turn. So instead of a helix one can expect domains, with the spins along the axis, up and down, as it was proposed for AuIn$_2$ in \cite{kbb}, when there is an anisotropy. This is similar to what we saw in the previous section, in the normal metal, for $\lambda=1$. So, if the sign found in section 3 is correct, we should have domains, and not a helix:

\begin{center}
\begin{tikzpicture}[scale=1]
\foreach \i in {0,...,23} {\pgfmathsetmacro{\t}{15*\i}
\draw[blue,thick,->] ({.25*\i-.18*sin(\t)},{-.55*cos(\t)})--({.25*\i+.18*sin(\t)},{.55*cos(\t)});}
\draw[gray!60] (-.3,0)--(6.1,0);\node at (2.9,-1) {\small planar model, helix};
\begin{scope}[xshift=7.6cm]
\foreach \i in {0,...,23} \foreach \y in {-.45,0,.45} {\pgfmathtruncatemacro{\k}{mod(int(\i/6),2)}
\ifnum\k=0 \draw[magenta,thick,->] ({.25*\i-.09},\y)--({.25*\i+.12},\y);\else \draw[magenta!50!brown,thick,->] ({.25*\i+.12},\y)--({.25*\i-.09},\y);\fi}
\node at (2.9,-1) {\small Ising model, domains};\draw[gray,->] (-.3,-.75)--(6.1,-.75);
\end{scope}
\end{tikzpicture}

{\small The expected orders inside the superconductor, with the axis being horizontal.}
\end{center}

\begin{question}
What is the shape of the domains in the Ising model, inside the superconductor?
\end{question}

Let us discuss now a possible experiment. The nuclei take the temperature of the metal in a time $T_1$, which can be estimated from the Knight shift, by using the relation of Korringa, and we obtain
$$T_1T\simeq0.013\ {\rm s\cdot K}$$
which is 45 times less than for cadmium. So at 1 mK the time is $T_1\simeq13$ seconds only, instead of 10 minutes. The nuclei can be polarized quickly, but they are heated quickly too. This is where the superconductor helps, because far below $4.15$ K almost all the electrons are paired, and this relaxation should disappear \cite{hsl}, as soon as the magnetic field goes below the critical value.

The entropy at the ordering temperature is computed by {\tt entropy.py}, by integrating the energy given by the simulation, with $J_1=J_2$ and $L=16$, and with the values of $T_c$ for sizes 10 and 20. Then {\tt experiment.py} computes the temperature of the metal which gives this entropy in a field of 7 tesla, by taking into account the 4 states of the nuclei 201, for a powder:

\begin{center}
\begin{tabular}{|c|c|c|}
\hline
&entropy at $T_c$, per spin, over $\ln2$&metal at 7 tesla (mK)\\
\hline
Ising model, natural&0.45&0.8\\
\hline
planar model, natural&0.25&0.6\\
\hline
isotope 199 only, $c_1=1$&0.61&1.5\\
\hline
\end{tabular}
\end{center}

These temperatures are not extreme, but the computation assumes that the entropy of the nuclei remains constant when removing the field. For the isotope 199 only, the starting point of 1.5 mK is similar to what is needed for cadmium with $p=1$, but the order appears at about $0.8$ $\mu$K, instead of 42 nK. In natural mercury the nuclei 201 bring also a complication, because above $|\Delta|\simeq2.8$ mK their entropy is $\ln4$ instead of $\ln2$. But this is not a big problem, since at 1 mK the extra part is already mostly gone.

As for seeing the order, the critical field gives the entropy of the nuclei, as for cadmium, but the effect is relatively smaller, since the field created by the aligned nuclei is $0.43$ gauss for natural mercury, and $1.4$ gauss for the isotope 199 only, to be compared with 413 gauss. With neutrons, there is some good news. The part of the scattering which depends on the spin was measured recently for the isotope 199, and is very big, with the corresponding length being $-16.2\pm2.0$ fm \cite{abe}. For cadmium the similar number was almost unknown. The bad news is that the isotope 199 absorbs the neutrons strongly, with a cross section of about 2150 barns \cite{sea}, so only thin samples can be used.

In conclusion, mercury has couplings which are much bigger than those of cadmium, 2 kinds of spins, which can be mixed in any proportion, and with the order being a theorem for the couplings of the 12 neighbors, and with the kind of order depending on a few percent in the wavelength of the electrons. The first thing to be done is a measurement at usual temperatures, for finding the couplings. According to Theorem 4.3, this can be the resonance of the isotope 199 in samples having the same concentration of nuclei 201, and various concentrations of nuclei 199, the rest being isotopes without spin.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{abe}C. Abel et al., Measurement of the neutron incoherent scattering length of $^{199}$Hg using stored ultracold neutrons, {\em Phys. Rev. C}, \mbox{doi:10.1103/qtwt-drlz}.

\bibitem{acn}M. Aizenman, J.T. Chayes, L. Chayes and C.M. Newman, The phase boundary in dilute and random Ising and Potts ferromagnets, {\em J. Phys. A} {\bf 20} (1987), L313--L318.

\bibitem{and}P.W. Anderson, Knight shift in superconductors, {\em Phys. Rev. Lett.} {\bf 3} (1959), 325--326.

\bibitem{ans}P.W. Anderson and H. Suhl, Spin alignment in the superconducting state, {\em Phys. Rev.} {\bf 116} (1959), 898--900.

\bibitem{bar}C.S. Barrett, The structure of mercury at low temperatures, {\em Acta Cryst.} {\bf 10} (1957), 58--60.

\bibitem{bie}J. Biero\'n, P. Pyykk\"o and P. J\"onsson, Nuclear quadrupole moment of $^{201}$Hg, {\em Phys. Rev. A} {\bf 71} (2005), 012502.

\bibitem{bsd}P. Blaha, K. Schwarz and P.H. Dederichs, First-principles calculation of the electric-field gradient in hcp metals, {\em Phys. Rev. B} {\bf 37} (1988), 2792--2796.

\bibitem{wei}W.E. Blumberg, J. Eisinger and R.G. Shulman, Isotope effect of nuclear magnetic resonances in metallic mercury, {\em J. Phys. Chem. Solids} {\bf 26} (1965), 1187--1194.

\bibitem{bba}F. Borsa and R.G. Barnes, Temperature dependence of the isotropic and anisotropic Knight shift in polycrystalline cadmium and $\beta$-tin, {\em J. Phys. Chem. Solids} {\bf 27} (1966), 567--573.

\bibitem{cam}K. Choudhary, J.N. Ansari, I.I. Mazin and K.L. Sauer, Density functional theory-based electric field gradient database, {\em Sci. Data} {\bf 7} (2020), 362.

\bibitem{dga}P. Dario and C. Garban, Phase transitions for the XY model in non-uniformly elliptic and Poisson-Voronoi environments, \mbox{arXiv:2311.16546}.

\bibitem{elk}J.K. Dewhurst, S. Sharma et al., The Elk code, {\tt elk.sourceforge.io}.

\bibitem{dva}M.D. Donsker and S.R.S. Varadhan, On the number of distinct sites visited by a random walk, {\em Comm. Pure Appl. Math.} {\bf 32} (1979), 721--747.

\bibitem{ena}T. Emig and T. Nattermann, A new disorder driven roughening transition of charge density waves and flux line lattices, {\em Phys. Rev. Lett.} {\bf 79} (1997), 5090--5093.

\bibitem{eve}H.G. Evertz, The loop algorithm, {\em Adv. Phys.} {\bf 52} (2003), 1--66.

\bibitem{fis}M.E. Fisher, Critical temperatures of anisotropic Ising lattices. II. General upper bounds, {\em Phys. Rev.} {\bf 162} (1967), 480--485.

\bibitem{fbk}B. Fornal et al., Effective charge of the $\pi h_{11/2}$ orbital and the electric field gradient of Hg from the yrast structure of $^{206}$Hg, {\em Phys. Rev. Lett.} {\bf 87} (2001), 212501.

\bibitem{fka}C.M. Fortuin and P.W. Kasteleyn, On the random-cluster model. I. Introduction and relation to other models, {\em Physica} {\bf 57} (1972), 536--564.

\bibitem{gbp}M.G. Gonzalez, B. Bernu, L. Pierre and L. Messio, Finite-temperature phase transitions in $S=1/2$ three-dimensional Heisenberg magnets from high-temperature series expansions, {\em Phys. Rev. B} {\bf 107} (2023), 235151.

\bibitem{grf}R.B. Griffiths, Correlations in Ising ferromagnets, {\em J. Math. Phys.} {\bf 8} (1967), 478--489.

\bibitem{gri}G. Grimmett, The random-cluster model, Springer (2006).

\bibitem{hsa}H. Haas et al., Free molecule studies by perturbed $\gamma$-$\gamma$ angular correlation: a new path to accurate nuclear quadrupole moments, {\em Phys. Rev. Lett.} {\bf 126} (2021), 103001.

\bibitem{hsh}H. Haas and D.A. Shirley, Nuclear quadrupole interaction studies by perturbed angular correlations, {\em J. Chem. Phys.} {\bf 58} (1973), 3339--3355.

\bibitem{hsl}L.C. Hebel and C.P. Slichter, Nuclear spin relaxation in normal and superconducting aluminum, {\em Phys. Rev.} {\bf 113} (1959), 1504--1519.

\bibitem{ima}Y. Imry and S.K. Ma, Random-field instability of the ordered state of continuous symmetry, {\em Phys. Rev. Lett.} {\bf 35} (1975), 1399--1401.

\bibitem{kes}H. Kesten, Percolation theory for mathematicians, Birkh\"auser (1982).

\bibitem{kah}W.D. Knight, G.M. Androes and R.H. Hammond, Nuclear magnetic resonance in a superconductor, {\em Phys. Rev.} {\bf 104} (1956), 852--853.

\bibitem{krf}K. Krien, F. Reuschenbach, J.C. Soares, R. Vianden, R. Trzcinski, K. Freitag, M. Hage-Ali and P. Siffert, Quadrupole interaction studies of Hg in Zn and lattice location of Hg and Au in Zn, {\em Hyperfine Interact.} {\bf 7} (1979), 413--423.

\bibitem{kbb}M.L. Kuli\'c, A.I. Buzdin and L.N. Bulaevskii, Theory of interplay of nuclear magnetism and superconductivity in AuIn$_2$, {\em Phys. Rev. B} {\bf 56} (1997), R11415--R11418.

\bibitem{lss}T.M. Liggett, R.H. Schonmann and A.M. Stacey, Domination by product measures, {\em Ann. Probab.} {\bf 25} (1997), 71--95.

\bibitem{lmz}C.D. Lorenz, R. May and R.M. Ziff, Similarity of percolation thresholds on the hcp and fcc lattices, {\em J. Stat. Phys.} {\bf 98} (2000), 961--970.

\bibitem{lcd}Lynx and Claude, Sound, spins and percolation in cadmium crystals, zenodo:25729133 (2026).

\bibitem{lka}D.H. Lyons and T.A. Kaplan, Method for determining ground-state spin configurations, {\em Phys. Rev.} {\bf 120} (1960), 1580--1585.

\bibitem{nat}T. Nattermann, Scaling approach to pinning: charge density waves and giant flux creep in superconductors, {\em Phys. Rev. Lett.} {\bf 64} (1990), 2454--2457.

\bibitem{olo}A.S. Oja and O.V. Lounasmaa, Nuclear magnetic ordering in simple metals at positive and negative nanokelvin temperatures, {\em Rev. Mod. Phys.} {\bf 69} (1997), 1--136.

\bibitem{oab}OpenAI, Bloch's law for finite-range Heisenberg ferromagnets in three dimensions, github (2026).

\bibitem{oai}OpenAI, Spontaneous magnetization in the quantum Heisenberg ferromagnet, github (2026).

\bibitem{pbe}J.P. Perdew, K. Burke and M. Ernzerhof, Generalized gradient approximation made simple, {\em Phys. Rev. Lett.} {\bf 77} (1996), 3865--3868.

\bibitem{pve}C.E. Pfister and Y. Velenik, Random-cluster representation of the Ashkin-Teller model, {\em J. Stat. Phys.} {\bf 88} (1997), 1295--1331.

\bibitem{rkr}R.S. Raghavan, E.N. Kaufmann and P. Raghavan, Universal correlation of electronic and ionic field gradients in noncubic metals, {\em Phys. Rev. Lett.} {\bf 34} (1975), 1280--1283.

\bibitem{rrk}R.S. Raghavan, P. Raghavan and E.N. Kaufmann, Determination of the sign and magnitude of the nuclear quadrupole interaction by $\beta$-$\gamma$ directional correlations, {\em Phys. Rev. C} {\bf 12} (1975), 2022--2032.

\bibitem{rei}F. Reif, Study of superconducting Hg by nuclear magnetic resonance techniques, {\em Phys. Rev.} {\bf 106} (1957), 208--220.

\bibitem{rki}M.A. Ruderman and C. Kittel, Indirect exchange coupling of nuclear magnetic moments by conduction electrons, {\em Phys. Rev.} {\bf 96} (1954), 99--102.

\bibitem{sbb}R.D. Schram, G.T. Barkema, R.H. Bisseling and N. Clisby, Exact enumeration of self-avoiding walks on BCC and FCC lattices, {\em J. Stat. Mech.} (2017), 083208.

\bibitem{sea}V.F. Sears, Neutron scattering lengths and cross sections, {\em Neutron News} {\bf 3} (1992), 29--37.

\bibitem{sto}N.J. Stone, Table of nuclear magnetic dipole and electric quadrupole moments, {\em At. Data Nucl. Data Tables} {\bf 90} (2005), 75--176.

\bibitem{sja}J. Stre\v cka and M. Ja\v s\v cur, Magnetic properties of exactly solvable doubly decorated Ising-Heisenberg planar models, {\em Phys. Rev. B} {\bf 66} (2002), 174415.

\bibitem{swe}C.A. Swenson, Phase transition in solid mercury, {\em Phys. Rev.} {\bf 111} (1958), 82--91.

\bibitem{tcs}Teo 2.2 and Claude 5.6, Spin temperature and entropy in silver crystals, zenodo:25684138 (2026).

\bibitem{tot}B. T\'oth, Improved lower bound on the thermodynamic pressure of the spin 1/2 Heisenberg ferromagnet, {\em Lett. Math. Phys.} {\bf 28} (1993), 75--84.

\bibitem{uel}D. Ueltschi, Random loop representations for quantum spin systems, {\em J. Math. Phys.} {\bf 54} (2013), 083301.

\bibitem{vve}J.H. Van Vleck, The dipolar broadening of magnetic resonance lines in crystals, {\em Phys. Rev.} {\bf 74} (1948), 1168--1183.

\bibitem{wzz}J. Wang, Z. Zhou, W. Zhang, T.M. Garoni and Y. Deng, Bond and site percolation in three dimensions, {\em Phys. Rev. E} {\bf 87} (2013), 052107.

\end{thebibliography}
\end{document}